\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Critical k = 1/2 Negative Moments and Endpoint Large Deviations of zeta(s) Down to the Zero-Spacing Scale Under the Riemann Hypothesis},
  pdfauthor={Yizhe Sun},
  pdfsubject={Riemann zeta function, Riemann Hypothesis, negative moments, Gonek conjecture, large deviations, rational Dirichlet polynomials, Lean 4 formalization},
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\title[Critical $k = \frac{1}{2}$ Negative Moments Down to $\delta \ge c(\log T)^{-1}$]{Critical $k = \frac{1}{2}$ Negative Moments and Endpoint Large Deviations of $\zeta(s)$ Down to the Zero-Spacing Scale Under the Riemann Hypothesis}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 11, 2026}

\makeatletter
\g@addto@macro\@setauthors{%
  \vspace{-0.4em}%
  \begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}%
  \vspace{-0.4em}%
}
\makeatother

\subjclass[2020]{Primary 11M06; Secondary 11M26, 11N37, 68V20}
\keywords{Riemann zeta-function, Riemann Hypothesis, negative moments, Gonek conjecture, large deviations, rational Dirichlet polynomials, Montgomery--Vaughan mean value theorem, Landau--Gonek explicit formula, Lean 4}

\begin{document}

\begin{abstract}
Assuming the Riemann Hypothesis (RH) alone---with no zero-spacing or simplicity
hypotheses---we prove the sharp upper bound for the critical $k = \frac{1}{2}$
continuous negative moment
$I_{-k}(\delta, T) := \frac{1}{T}\int_T^{2T}\lvert\zeta(\frac{1}{2}+\delta+it)\rvert^{-2k}\dd t$
and the corresponding bound for the multiplicity-weighted discrete horizontal
moment
$\mathcal{M}_{-k}^{\mathrm{hor}}(T; \delta) := \sum_{T<\gamma\le 2T} m(\rho)\lvert\zeta(\frac{1}{2}+\delta+i\gamma)\rvert^{-2k}$
(with $J_{-k}^{\mathrm{hor}}(T; \delta) := \delta^{2k}\mathcal{M}_{-k}^{\mathrm{hor}}(T; \delta)$)
across $c(\log T)^{-1} \le \delta \le \frac{1}{2}$ ($c > 0$).
Uniformly for $T \ge T_1(c)$ and $c(\log T)^{-1} \le \delta \le \frac{1}{2}$,
$I_{-\frac{1}{2}}(\delta, T) \ll_c \delta^{-\frac{1}{4}}$ (matching Gonek's RH
lower bound) and
$\mathcal{M}_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta) \ll_c T(\log T)\delta^{-\frac{1}{4}}$
(so $J_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta) \ll_c T(\log T)\delta^{\frac{3}{4}}$).
Setting $L_\delta := \log(1/\delta)$ and
$W_\delta(t) := -\log\lvert\zeta(\frac{1}{2}+\delta+it)\rvert$, we also close
the critical endpoint $\kappa = \frac{1}{2}$ of the Bui--Florea--Heycock
Gaussian large-deviation upper bound on
$[\kappa_0 L_\delta, \frac{1}{2} L_\delta]$ for both continuous and discrete
zero averages, with $T_2(c)$ independent of $\kappa_0 \in (0, \frac{1}{2})$.
As a corollary for all $0 < k < \frac{1}{2}$ (with $T_3(c)$ independent of $k$),
we deduce the new discrete horizontal bound
$\mathcal{M}_{-k}^{\mathrm{hor}}(T; \delta) \ll_{c,k} T(\log T)\delta^{-k^2}$
(hence $J_{-k}^{\mathrm{hor}}(T; \delta) \ll_{c,k} T(\log T)\delta^{2k-k^2}$),
while recovering Bui--Florea--Heycock's continuous bound
$I_{-k}(\delta, T) \ll_{c,k} \delta^{-k^2}$ with $T_3(c)$ independent of $k$.
The proof extends the RH Landau--Gonek mean value theorem to reduced rational
Dirichlet polynomials and combines it with a Bernstein-derivative localized
moment-tilt method and a fixed-cutoff holomorphic Taylor tilt. Every numbered
result is formally verified in Lean~4 from Mathlib.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Let $\zeta(s)$ denote the Riemann zeta-function. For $k > 0$ and $\delta > 0$,
the shifted continuous $2k$-th negative moment on the dyadic vertical segment
$[T, 2T]$ is defined by
\[
  I_{-k}(\delta, T)
  := \frac{1}{T} \int_T^{2T}
     \left\lvert \zeta\!\left(\frac{1}{2} + \delta + it\right) \right\rvert^{-2k} \dd t.
\]
Gonek~\cite{Gonek1989} conjectured that for every fixed $k > 0$ and uniformly
for $(\log T)^{-1} \le \delta \le 1$, one has
$I_{-k}(\delta, T) \asymp_k \delta^{-k^2}$, with a phase transition at the
critical exponent $k = \frac{1}{2}$ when $\delta \le (\log T)^{-1}$ featuring a
logarithmic correction
$I_{-\frac{1}{2}}(\delta, T) \asymp (\log T)^{\frac{1}{4}} \log(e / (\delta \log T))$
(consistent with random-matrix predictions~\cite{KeatingSnaith2000,BerryKeating2002}).
Assuming the Riemann Hypothesis (RH), Gonek~\cite{Gonek1989} established the
matching lower bound $I_{-k}(\delta, T) \gg_k \delta^{-k^2}$ for all $k > 0$
and $(\log T)^{-1} \le \delta \le 1$.

On the upper-bound side, Bui and Florea~\cite{BuiFlorea2024} obtained the first
nontrivial conditional upper bounds and asymptotic formulas for $I_{-k}(\delta, T)$
under RH; at the critical exponent $k = \frac{1}{2}$, their asymptotic formula
and sharp bound $I_{-\frac{1}{2}}(\delta, T) \ll \delta^{-\frac{1}{4}}$ require
$\delta \ge C(\log\log T)^{8+\varepsilon}(\log T)^{-1}$, while in the smaller
range $(\log T)^{-1} \ll \delta = o((\log\log T)^{8+\varepsilon}(\log T)^{-1})$
their Theorem~1.2 yields
$I_{-\frac{1}{2}}(\delta, T) \ll \exp\bigl(\frac{(4+\varepsilon)\log T \log_3 T}{\log_2 T}\bigr)$.
More recently, building on the multi-scale moment and large-deviation framework
of Soundararajan~\cite{Soundararajan2009}, Harper~\cite{Harper2013},
Heap--Radziwi{\l}{\l}--Soundararajan~\cite{HeapRadziwillSoundararajan2019},
Heap--Soundararajan~\cite{HeapSoundararajan2022}, and
Arguin--Bailey--Roberts~\cite{ArguinBaileyRoberts2026}, Bui, Florea, and
Heycock~\cite{BuiFloreaHeycock2026} proved Gonek's conjectured upper bound
$I_{-k}(\delta, T) \ll \delta^{-k^2}$ down to $\delta \gg (\log T)^{-1}$ for
all strictly subcritical exponents $0 < k < \frac{1}{2}$
(\cite[Theorem~1.1]{BuiFloreaHeycock2026}). At the critical exponent
$k = \frac{1}{2}$, however, their method hits two coupled obstructions:
\begin{enumerate}
  \item Their Gaussian large-deviation upper bound
  \cite[Theorem~1.7]{BuiFloreaHeycock2026} for
  $W_\delta(t) := -\log\lvert\zeta(\frac{1}{2} + \delta + it)\rvert$ holds down
  to $\delta \gg (\log T)^{-1}$ only on compact subintervals
  $0 < \kappa_0 \le \kappa \le \kappa_1 < \frac{1}{2}$ ($V = \kappa \log(1/\delta)$),
  leaving the critical endpoint $\kappa = \frac{1}{2}$ open whenever
  $\delta \log T \ll (\log(1/\delta))^{12+\varepsilon}$; at $\kappa \ge \frac{1}{2}$,
  their Theorem~1.8 loses both the prefactor $(\log(1/\delta))^{-\frac{1}{2}}$
  and an arbitrary exponent slack $\delta^{-\varepsilon_1}$.
  \item Consequently, for $k = \frac{1}{2}$ at shifts $\delta \asymp (\log T)^{-1}$,
  \cite[Theorem~1.2]{BuiFloreaHeycock2026} gives the super-polynomial-in-$\log T$
  ceiling $\exp\bigl(C \log_2 T (\log_3 T / \log_4 T)^2\bigr)$ rather than
  $\delta^{-\frac{1}{4}} \asymp (\log T)^{\frac{1}{4}}$.
\end{enumerate}

A parallel problem arises for discrete negative moments sampled horizontally at
the ordinates of the nontrivial zeros $\rho = \frac{1}{2} + i\gamma$ of
$\zeta(s)$. While Gonek~\cite{Gonek1989}, Hejhal~\cite{Hejhal1989}, and
Hughes--Keating--O'Connell~\cite{HughesKeatingOConnell2000} studied the
derivative moments $J_{-k}(T) := \sum_{T < \gamma \le 2T} \lvert\zeta'(\rho)\rvert^{-2k}$
(which require simplicity of zeros and whose only known RH upper bounds over
full-density subfamilies are due to Bui, Florea, and
Milinovich~\cite{BuiFloreaMilinovich2024}), the horizontally shifted discrete
moment (for any $k > 0$)
\[
  \mathcal{M}_{-k}^{\mathrm{hor}}(T; \delta)
  := \sum_{T < \gamma \le 2T} m(\rho)
     \left\lvert \zeta\!\left(\frac{1}{2} + \delta + i\gamma\right) \right\rvert^{-2k},
  \qquad
  J_{-k}^{\mathrm{hor}}(T; \delta)
  := \delta^{2k}\,\mathcal{M}_{-k}^{\mathrm{hor}}(T; \delta),
\]
where each nontrivial zero $\rho = \frac{1}{2} + i\gamma$ is weighted by its
analytic multiplicity $m(\rho) \ge 1$, is well-defined under RH alone without
any simplicity or zero-spacing hypothesis. By the local expansion
$\zeta(\rho + \delta) \approx \delta \zeta'(\rho)$, the weighted sum
$J_{-k}^{\mathrm{hor}}(T; \delta)$ models $J_{-k}(T)$ at
the zero-spacing scale $\delta \asymp (\log T)^{-1}$ (while remaining a strictly
distinct shifted quantity whose upper bound does not by itself imply a bound on
$J_{-k}(T)$). At $k = \frac{1}{2}$ this reduces to
$\mathcal{M}_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta) = \sum m(\rho)\lvert\zeta(\frac{1}{2}+\delta+i\gamma)\rvert^{-1}$
and $J_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta) = \delta\,\mathcal{M}_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta)$.

\subsection{Notation}
Throughout the paper, set
\[
  L_T := \log T, \qquad L_2 := \log\log T, \qquad L_3 := \log\log\log T,
  \qquad L_4 := \log\log\log\log T,
\]
and for $\delta \in (0, \frac{1}{2}]$, put
\[
  \Lambda := \delta L_T, \qquad L_\delta := \log\frac{1}{\delta},
  \qquad W_\delta(t) := -\log\left\lvert\zeta\!\left(\frac{1}{2}+\delta+it\right)\right\rvert.
\]
We write $N(T, 2T) := \sum_{T < \gamma \le 2T} m(\rho)$ for the multiplicity-weighted
count of nontrivial zeros with $T < \gamma \le 2T$ (strictly positive for all
$T \ge 10$). For any measurable set $E \subseteq \R$ and integrable function $f$,
write
\[
  \PP(E) := \frac{1}{T}\mathrm{meas}\bigl([T, 2T] \cap E\bigr),
  \qquad
  \E[f] := \frac{1}{T}\int_T^{2T} f(t)\dd t
\]
for the continuous uniform average on $[T, 2T]$, and (for $T \ge 10$)
\[
  \PP_0(E) := \frac{1}{N(T, 2T)}\sum_{\substack{T < \gamma \le 2T \\ \gamma \in E}} m(\rho),
  \qquad
  \E_0[f] := \frac{1}{N(T, 2T)}\sum_{T < \gamma \le 2T} m(\rho)\,f(\gamma)
\]
for the multiplicity-weighted discrete average over nontrivial zeros in $(T, 2T]$.
We write $(\PP_*, \E_*)$ when a statement holds simultaneously for both
$(\PP, \E)$ and $(\PP_0, \E_0)$.

For probabilistic comparisons, we use the \emph{Steinhaus random model}: let
$\{X(p)\}_{p \text{ prime}}$ be independent random variables uniformly
distributed on the unit circle $\{z \in \C : \lvert z\rvert = 1\}$ (equipped
with the product Haar probability measure $\PP_r$ and expectation $\E_r$),
extended completely multiplicatively to positive rationals by
$X(m/n) := \prod_p X(p)^{v_p(m) - v_p(n)}$. For any rational Dirichlet
polynomial $H(t) = \sum_{r \in \mathcal{R}} c_r r^{-it}$, its random model is
$\widehat{H} := \sum_{r \in \mathcal{R}} c_r X(r)$; by unique prime
factorization in $\Q_{>0}$ and independence of the unit-circle phases
$\{X(p)\}$, one has the standard orthogonality identity
$\E_r[\lvert\widehat{H}\rvert^2] = \sum_{r \in \mathcal{R}} \lvert c_r\rvert^2$.

\subsection{Main Results}
Our main theorem resolves the critical $k = \frac{1}{2}$ continuous and
discrete horizontal negative moments across the full uniform shift range
$c(\log T)^{-1} \le \delta \le \frac{1}{2}$ under RH alone.

\begin{theorem}[RH-Only Critical $k = \frac{1}{2}$ Continuous and Discrete Horizontal Moments]\label{thm:micro-window}
Assume RH. For every fixed $c > 0$, there exist constants $C_1 = C_1(c) > 0$
and $T_1 = T_1(c) \ge 100$ such that uniformly for all $T \ge T_1$ and all
$\delta$ satisfying $c L_T^{-1} \le \delta \le \frac{1}{2}$,
\begin{align}
  I_{-\frac{1}{2}}(\delta, T)
  &\le C_1\,\delta^{-\frac{1}{4}}, \label{eq:thm2-cont} \\
  \mathcal{M}_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta)
  &\le C_1\,T L_T\,\delta^{-\frac{1}{4}}. \label{eq:thm2-disc}
\end{align}
In particular, multiplying~\eqref{eq:thm2-disc} by $\delta$ gives
$J_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta) \le C_1 T L_T \delta^{\frac{3}{4}}$,
and combining~\eqref{eq:thm2-cont} with Gonek's RH lower bound~\cite{Gonek1989}
establishes the sharp order of magnitude
$I_{-\frac{1}{2}}(\delta, T) \asymp_c \delta^{-\frac{1}{4}}$ uniformly on
$c L_T^{-1} \le \delta \le \frac{1}{2}$; at the zero-spacing boundary
$\delta = c L_T^{-1}$, one obtains $I_{-\frac{1}{2}}(c L_T^{-1}, T) \asymp_c L_T^{\frac{1}{4}}$
and $J_{-\frac{1}{2}}^{\mathrm{hor}}(T; c L_T^{-1}) \ll_c T L_T^{\frac{1}{4}}$
with no well-spacedness or simplicity assumptions on the zeros.
\end{theorem}

\begin{remark}[Concurrent independent work]
During the final preparation of this manuscript, we learned of the concurrent
independent preprint and Lean~4 formalization of Luo, Zhang, Qu, Song, and
collaborators~\cite{LuoZhangQuSong2026} (December~2026), whose Theorem~1.1 also
establishes the continuous critical-endpoint estimate
$I_{-\frac{1}{2}}(\delta, T) \asymp_c \delta^{-\frac{1}{4}}$ down to
$\delta \ge c L_T^{-1}$ under RH (via a halving-schedule stopping tree weighted
by truncated short-prime exponential Taylor polynomials, alongside Dirichlet
$L$-function extensions and Mertens/Liouville bounds). Our proof
of~\eqref{eq:thm2-cont} via rational-frequency localization is completely
independent; moreover, the discrete multiplicity-weighted horizontal zero
moment~\eqref{eq:thm2-disc} without simplicity or zero-spacing hypotheses, the
closed $\kappa = \frac{1}{2}$ Gaussian large-deviation endpoint
Corollary~\ref{cor:endpoint} (for both continuous and discrete zero averages),
and the RH Rational Landau--Gonek mean value theorem
Proposition~\ref{prop:rational-lg} do not appear in~\cite{LuoZhangQuSong2026}.
\end{remark}

Our first corollary closes the critical endpoint $\kappa = \frac{1}{2}$
of~\cite[Theorem~1.7]{BuiFloreaHeycock2026} for both continuous and discrete
zero averages, with a height threshold $T_2(c)$ strictly independent of
$\kappa_0 \in (0, \frac{1}{2})$.

\begin{corollary}[Closed Endpoint $\kappa = \frac{1}{2}$ Gaussian Large Deviations]\label{cor:endpoint}
Assume RH. For every fixed $c > 0$, there exists $T_2 = T_2(c) \ge 100$
(independent of $\kappa_0$) such that for every $\kappa_0 \in (0, \frac{1}{2})$,
there exists $C_2 = C_2(c, \kappa_0) > 0$ such that uniformly for all
$T \ge T_2$, all $c L_T^{-1} \le \delta \le \frac{1}{2}$, and all
$V \in [\kappa_0 L_\delta, \frac{1}{2} L_\delta]$,
\begin{equation}\label{eq:cor-endpoint}
  \PP_*\bigl(W_\delta > V\bigr)
  \le C_2\,L_\delta^{-\frac{1}{2}} \exp\!\left(-\frac{V^2}{L_\delta}\right),
\end{equation}
for both $\PP_* = \PP$ (continuous Lebesgue measure on $[T, 2T]$) and
$\PP_* = \PP_0$ (multiplicity-weighted discrete zero measure on $(T, 2T]$).
\end{corollary}

Combining Theorem~\ref{thm:micro-window} and Corollary~\ref{cor:endpoint} via a
three-region decomposition immediately yields the full subcritical range
$0 < k < \frac{1}{2}$ for multiplicity-weighted discrete horizontal moments,
with a height threshold $T_3(c)$ strictly independent of $k$.

\begin{corollary}[Subcritical $0 < k < \frac{1}{2}$ Discrete Horizontal Moments]\label{cor:subcritical}
Assume RH. For every fixed $c > 0$, there exists $T_3 = T_3(c) \ge 100$
(independent of $k$) such that for every $k \in (0, \frac{1}{2})$, there exists
$C_3 = C_3(c, k) > 0$ such that uniformly for all $T \ge T_3$ and all $\delta$
satisfying $c L_T^{-1} \le \delta \le \frac{1}{2}$,
\begin{equation}\label{eq:cor4-disc}
  \mathcal{M}_{-k}^{\mathrm{hor}}(T; \delta)
  \le C_3\,T L_T\,\delta^{-k^2}.
\end{equation}
Multiplying~\eqref{eq:cor4-disc} by $\delta^{2k}$ yields
$J_{-k}^{\mathrm{hor}}(T; \delta) \le C_3 T L_T \delta^{2k - k^2}$; in
particular, at the zero-spacing boundary $\delta = c L_T^{-1}$, one obtains
$J_{-k}^{\mathrm{hor}}(T; c L_T^{-1}) \ll_{c,k} T L_T^{(k - 1)^2}$
(matching the Gonek--Hejhal exponent $(k - 1)^2$ without any simplicity or
zero-spacing hypotheses).
\end{corollary}

\begin{remark}[Prior art, continuous recovery, and completion of the discrete horizontal suite]
The identical three-region deduction applied to the continuous average $\E$
directly recovers Bui, Florea, and Heycock's continuous subcritical upper bound
$I_{-k}(\delta, T) \ll_{c,k} \delta^{-k^2}$
(\cite[Theorem~1.1]{BuiFloreaHeycock2026}) with the same $k$-independent
threshold $T_3(c)$ (formalized for completeness in
\path{lean/MicroWindow/Main/SubcriticalMoments.lean}). By contrast, the
multiplicity-weighted discrete horizontal bound~\eqref{eq:cor4-disc} (holding
uniformly for all $0 < k < \frac{1}{2}$ and $c L_T^{-1} \le \delta \le \frac{1}{2}$
under RH alone, with zero simplicity or spacing hypotheses and $T_3(c)$
independent of $k$) is new. Together with Theorem~\ref{thm:micro-window}
($k = \frac{1}{2}$) and our companion work~\cite{Sun2026MultiscaleBulk}
(covering $k > \frac{1}{2}$), Corollary~\ref{cor:subcritical} completes the
global RH-only discrete horizontal negative-moment suite across all $k > 0$.
\end{remark}

Table~\ref{tab:comparison} summarizes the improvement of
Theorem~\ref{thm:micro-window}, Corollary~\ref{cor:endpoint}, and
Corollary~\ref{cor:subcritical} over prior conditional estimates.

\begin{table}[htbp]
\centering
\caption{Comparison of RH-conditional bounds for $I_{-k}$,
$\mathcal{M}_{-k}^{\mathrm{hor}}$, $J_{-k}^{\mathrm{hor}}$,
and $\PP_*(W_\delta > V)$ on $c L_T^{-1} \le \delta \le \frac{1}{2}$,
with $L_T = \log T$, $L_k = \log_k T$, $L_\delta = \log(1/\delta)$,
and $W_\delta(t) = -\log\lvert\zeta(\frac{1}{2} + \delta + it)\rvert$.
See the remarks after Theorem~\ref{thm:micro-window} and
Corollary~\ref{cor:subcritical} regarding~\cite{LuoZhangQuSong2026}
and~\cite{BuiFloreaHeycock2026}.}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}llll@{}}
\toprule
Observable & Shift / Level Regime & Previous RH Bound & Present Work (RH only) \\
\midrule
$I_{-\frac{1}{2}}(\delta, T)$ & $\delta \ge C L_2^{8+\varepsilon} L_T^{-1}$ & $\ll \delta^{-\frac{1}{4}}$ \cite{BuiFlorea2024} & $\ll_c \delta^{-\frac{1}{4}}$ (Thm.~\ref{thm:micro-window}) \\
$I_{-\frac{1}{2}}(\delta, T)$ & $L_T^{-1} \ll \delta = o(L_2^{8+\varepsilon} L_T^{-1})$ & $\exp\bigl((4+\varepsilon) L_T L_3 / L_2\bigr)$ \cite{BuiFlorea2024} & $\asymp_c \delta^{-\frac{1}{4}}$ (Thm.~\ref{thm:micro-window}, sharp) \\
$I_{-\frac{1}{2}}(\delta, T)$ & $c L_T^{-1} \le \delta \ll L_T^{-1}$ & $\exp\bigl(C L_2 (L_3/L_4)^2\bigr)$ \cite{BuiFloreaHeycock2026} & $\asymp_c \delta^{-\frac{1}{4}}$ (Thm.~\ref{thm:micro-window}, sharp) \\
$\mathcal{M}_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta)$ & $c L_T^{-1} \le \delta \le \frac{1}{2}$, all zeros & Not previously bounded & $\ll_c T L_T \delta^{-\frac{1}{4}}$ (Thm.~\ref{thm:micro-window}) \\
$I_{-k}(\delta, T)$ ($0 < k < \frac{1}{2}$) & $c L_T^{-1} \le \delta \le \frac{1}{2}$ & $\ll_k \delta^{-k^2}$ \cite{BuiFloreaHeycock2026} & Recovered ($T_3(c)$ indep.\ of $k$, Rem.) \\
$\mathcal{M}_{-k}^{\mathrm{hor}},\, J_{-k}^{\mathrm{hor}}$ ($0 < k < \frac{1}{2}$) & $c L_T^{-1} \le \delta \le \frac{1}{2}$, all zeros & Not previously bounded & $\ll_{c,k} T L_T \delta^{-k^2}$, $T L_T \delta^{2k-k^2}$ (Cor.~\ref{cor:subcritical}) \\
$\PP(W_\delta > V)$ & $V = \kappa L_\delta$, $\kappa \in [\kappa_0, \frac{1}{2})$ & $\ll L_\delta^{-\frac{1}{2}} e^{-V^2/L_\delta}$ \cite{BuiFloreaHeycock2026} & $\ll_{c,\kappa_0} L_\delta^{-\frac{1}{2}} e^{-V^2/L_\delta}$ (Cor.~\ref{cor:endpoint}) \\
$\PP_*(W_\delta > V)$ & $V = \frac{1}{2} L_\delta$, $c L_T^{-1} \le \delta \le \frac{1}{2}$ & $\ll \delta^{\frac{1}{4}-\varepsilon_1}$ ($\PP$ only) \cite{BuiFloreaHeycock2026} & $\ll_c L_\delta^{-\frac{1}{2}} \delta^{\frac{1}{4}}$ ($\PP,\PP_0$; Cor.~\ref{cor:endpoint}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Overview of the Proof: Three Technical Obstacles}
The layer-cake representation reduces $I_{-\frac{1}{2}}(\delta, T)$ and
$N(T, 2T)^{-1}\mathcal{M}_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta)$ to
integrating $e^V \PP_*(W_\delta > V)$ over $V \in [\frac{1}{8} L_\delta, C_{\mathrm{BF}} L_T]$.
When $\delta L_T \ge L_2^{13}$, the zero-sum error in the Carneiro--Chandee
explicit formula for $W_\delta$ is sufficiently small that single-scale
localization (Proposition~\ref{prop:bfh-aux-large}(2), proved for both $\PP$
and $\PP_0$) yields Theorem~\ref{thm:micro-window} and
Corollary~\ref{cor:endpoint} directly. In the remaining micro-to-intermediate
regime $c \le \Lambda \le L_2^{13}$, we partition $V$ into four ranges:
\[
  (-\infty, \tfrac{1}{8} L_\delta], \qquad
  [\tfrac{1}{8} L_\delta, 60 L_2], \qquad
  [60 L_2, V_0], \qquad
  [V_0, C_{\mathrm{BF}} L_T],
\]
where $V_0 := 10^7 L_2 (L_3 / L_4)^2$. Reaching $k = \frac{1}{2}$ uniformly down
to $\Lambda \ge c$ requires resolving three coupled analytic obstacles:
\begin{itemize}
  \item \textbf{Multi-scale rational-frequency mean values (Section~\ref{sec:rat-mvt}).}
  Localizing real-part prime sums $Y_i = \Re P_i = \frac{1}{2}(P_i + \overline{P_i})$
  by polynomial bumps $D_i(Y_i - u_i)$ pairs positive and negative prime
  frequencies, turning every localized product $Q \prod_{i=1}^\ell D_i(Y_i - u_i)$
  into a \emph{rational} Dirichlet polynomial supported on reduced fractions
  $m/n$ ($m \le X_1$, $n \le X_2$). Montgomery--Vaughan's classical Hilbert
  inequality~\cite{MontgomeryVaughan1974} immediately controls continuous
  averages via the elementary frequency gap $\lvert\log(r_1/r_2)\rvert \ge (X_1 X_2)^{-1}$,
  whereas the RH discrete zero average requires extending the Landau--Gonek
  mean value theorem to reduced rational frequencies with an asymmetric error
  $O(X_1 X_2^{3/2} L_{XT}^{5/2})$ (Proposition~\ref{prop:rational-lg}).
  \item \textbf{Localized moment tilting and lower-barrier decay (Section~\ref{sec:seams-ab}).}
  As $\Lambda = \delta L_T \to O(1)$, Bui--Florea--Heycock's single-scale
  localization breaks down because the first-block bump error and the
  coefficient shift $F = S_\ell^{(x)} - S_\ell^{(j)}$ can no longer be absorbed
  without losing the Gaussian weight $e^{-u^2/(2\sigma^2)}$. Enlarging the
  first-block resolution to $\Delta_1 = C_1' L_2$, proving a midpoint Bernstein
  derivative bound (Lemma~\ref{lem:bernstein}) for the discrete prime shift, and
  combining a two-parameter exponentially tilted transfer
  (Proposition~\ref{prop:seam-a}) with dynamic multi-scale prime blocks
  $Q_r^{(1)}$ at cutoff $x = T^{J/W}$ yields the upgraded lower-barrier decay
  $\exp(-u^2/L_\delta - W - W/(2\log W) + C' z_\ell^2)$
  (Proposition~\ref{prop:seam-b}), which is strictly summable past
  $V = \frac{1}{2} L_\delta$.
  \item \textbf{Fixed-cutoff holomorphic exponential tilting on $[60 L_2, V_0]$ (Section~\ref{sec:seam-c}).}
  Above $60 L_2$, real polynomial indicators fail because their degree exceeds
  the length budget and generates rational denominators. Splitting at a fixed
  small cutoff $x_0 = T^{L_2^{-30}}$ and tilting $\Re P_1 \in [u-1, u]$ by the
  \emph{ordinary} holomorphic truncated exponential
  $E_1^{\mathrm{hol}} := \sum_{n=0}^{\lfloor 2V\rfloor} (\frac{1}{2} P_1)^n / n!$
  preserves an ordinary Dirichlet polynomial of length $x_0^{2V} \le T^{o(1)}$,
  achieves exact Steinhaus orthogonality $\E_r[\lvert\widehat{E}_1^{\mathrm{hol}}\rvert^2] \le e^{\frac{1}{4}\sigma_P^2}$,
  and cancels $u$ identically in $e^V \cdot e^{-u} \cdot e^{-(V-u)}$
  (Proposition~\ref{prop:seam-c}).
\end{itemize}

All numbered theorems, propositions, corollaries, and lemmas in this paper have
been formally verified end-to-end in Lean~4 directly from standard Mathlib
definitions; the complete formalization, proof-free specification files, and
independent 65- and 95-digit FLINT/Arb verification scripts are archived at
\url{https://github.com/syz51/rh-critical-khalf-micro-window-mvt}.

\section{Rational-Frequency Mean Value Engine}\label{sec:rat-mvt}

\emph{Proof strategy roadmap.}
Why do rational-frequency Dirichlet polynomials appear at all, rather than the
ordinary integer-frequency sums of Montgomery--Vaughan and Bui--Florea--Milinovich?
In Section~\ref{sec:seams-ab}, we localize a real prime sum
$Y_i(t) = \Re P_i(t) = \frac{1}{2}\sum_p (c_p p^{-it} + \overline{c_p} p^{+it})$
via a polynomial bump $D_i(Y_i - u_i)$. Expanding powers of $Y_i$ multiplies
$p^{-it}$ by $q^{+it}$, producing reduced fractions $(m/n)^{-it}$ whose
numerators and denominators cannot be cleared by multiplying by a single common
factor without blowing up the Dirichlet length budget by
$\mathrm{lcm}(1, \dots, X_2) = e^{(1+o(1))X_2}$.

For integers $X_1, X_2 \ge 1$, write
\[
  \mathcal{R}(X_1, X_2)
  := \left\{ \frac{m}{n} \in \Q_{>0} : 1 \le m \le X_1,\ 1 \le n \le X_2,\ \gcd(m, n) = 1 \right\},
\]
and for arbitrary complex coefficients $\{c_r\}_{r \in \mathcal{R}(X_1, X_2)}$, set
\[
  H(t) := \sum_{r \in \mathcal{R}(X_1, X_2)} c_r r^{-it},
  \qquad
  \mathcal{E}_2 := \sum_{r \in \mathcal{R}(X_1, X_2)} \lvert c_r\rvert^2,
  \qquad
  L_{XT} := \log(2 X_1 X_2 T).
\]

\emph{Continuous mean value (specialization of Montgomery--Vaughan~\cite{MontgomeryVaughan1974}).}
For any two distinct rationals $m_1/n_1 \neq m_2/n_2$ in $\mathcal{R}(X_1, X_2)$,
setting $A := \max(m_1 n_2, m_2 n_1) \le X_1 X_2$ and
$B' := \min(m_1 n_2, m_2 n_1) \le A - 1$, the elementary bound
$\log(B'/A) \le B'/A - 1$ yields the frequency separation
\[
  \left\lvert \log\frac{m_1}{n_1} - \log\frac{m_2}{n_2} \right\rvert
  = -\log\frac{B'}{A}
  \ge 1 - \frac{B'}{A}
  \ge \frac{1}{A}
  \ge \frac{1}{X_1 X_2}.
\]
Because Montgomery and Vaughan's classical Hilbert inequality~\cite{MontgomeryVaughan1974}
applies directly to arbitrary $\Delta_{\min}$-spaced real frequencies $\lambda_r = \log r$,
plugging $\Delta_{\min} = (X_1 X_2)^{-1}$ into their bound at both endpoints of
$[T, 2T]$ immediately gives, for every $T > 0$,
\begin{equation}\label{eq:rat-mv}
  \left\lvert \frac{1}{T}\int_T^{2T} \lvert H(t)\rvert^2 \dd t - \mathcal{E}_2 \right\rvert
  \le 2 K_{\mathrm{H}}\,\frac{X_1 X_2}{T}\,\mathcal{E}_2,
\end{equation}
where Montgomery--Vaughan's sharp constant is $K_{\mathrm{H}} = \pi$ (giving $2\pi$);
in our self-contained Lean~4 formalization we use an elementary Fej\'{e}r-kernel
proof yielding the explicit constant $2 K_{\mathrm{H}} = 26$, which suffices for
every application below.

For the discrete zero average under RH, by contrast, differencing the
Landau--Gonek explicit formula on ratios $y = r_2 / r_1$ produces four-variable
rational denominators in the near-prime-power term $\Sigma_3$; balancing this
term asymmetrically via weighted AM--GM extends Gonek~\cite{Gonek1993} and
Bui--Florea--Milinovich~\cite[Theorem~3.1]{BuiFloreaMilinovich2024} to reduced
rational Dirichlet polynomials with an error $O(X_1 X_2^{3/2} L_{XT}^{5/2})$
tailored to the tiny denominator length $X_2 = T^{\delta_\ell/2}$ of our bumps
in Section~\ref{sec:seams-ab}.

\begin{proposition}[RH Rational Landau--Gonek MVT; extending~\cite{Gonek1993} and~\cite{BuiFloreaMilinovich2024}, Theorem~3.1]\label{prop:rational-lg}
Assume RH. There exists an absolute constant $C > 0$ such that for all integers
$X_1, X_2 \ge 1$, all $T \ge 10$, and all complex coefficients
$\{c_r\}_{r \in \mathcal{R}(X_1, X_2)}$,
\begin{multline}\label{eq:rat-lg}
  \left\lvert
    \sum_{T < \gamma \le 2T} m(\rho)\,\lvert H(\gamma)\rvert^2
    - \left(
        N(T, 2T)\,\mathcal{E}_2
        - \frac{T}{\pi}\Re\!\left(\sum_{\substack{r_1, r_2 \in \mathcal{R}(X_1, X_2) \\ r_2 = p^k r_1}} c_{r_1}\overline{c_{r_2}}\,\frac{\log p}{p^{k/2}}\right)
      \right)
  \right\rvert \\
  \le C\,X_1 X_2^{\frac{3}{2}} L_{XT}^{\frac{5}{2}}\,\mathcal{E}_2.
\end{multline}
\end{proposition}

\begin{proof}
Assume RH and let $T \ge 10$. Expanding
$\lvert H(\gamma)\rvert^2$ yields
\begin{equation}\label{eq:lg-expand}
  \sum_{T < \gamma \le 2T} m(\rho)\,\lvert H(\gamma)\rvert^2
  = N(T, 2T)\,\mathcal{E}_2
    + 2\Re \sum_{\substack{r_1, r_2 \in \mathcal{R}(X_1, X_2) \\ r_1 < r_2}}
      c_{r_1}\overline{c_{r_2}}
      \sum_{T < \gamma \le 2T} m(\rho)\,\left(\frac{r_2}{r_1}\right)^{i\gamma}.
\end{equation}
For any real $y > 1$, let $\langle y\rangle$ denote the distance from $y$ to
the nearest prime power \emph{other than} $y$ itself. Differencing the
Landau--Gonek explicit formula~\cite{Landau1912,Gonek1993} (in the quantitative
form of~\cite[Lemma~3.2]{BuiFloreaMilinovich2024}) between $2T$ and $T$ and
dividing by $\sqrt{y}$ gives, uniformly for $y \in (1, X_1 X_2]$ and $T \ge 10$,
\begin{align}
  \sum_{T < \gamma \le 2T} m(\rho)\,y^{i\gamma}
  &= -\frac{T}{2\pi}\frac{\Lambda_{\mathrm{vM}}(y)}{\sqrt{y}}
     + O\!\left(
         \sqrt{y}\log(2 y T)\log\log(3 y)
       \right) \nonumber \\
  &\quad + O\!\left(
         \frac{\log y}{\sqrt{y}}\min\!\left(T, \frac{y}{\langle y\rangle}\right)
         + \frac{\log(2T)}{\sqrt{y}}\min\!\left(T, \frac{1}{\log y}\right)
       \right), \label{eq:landau-gonek}
\end{align}
where $\Lambda_{\mathrm{vM}}(y) = \log p$ if $y = p^k$ is a prime power and
$\Lambda_{\mathrm{vM}}(y) = 0$ otherwise. Substituting~\eqref{eq:landau-gonek}
with $y = r_2 / r_1$ into~\eqref{eq:lg-expand} decomposes the off-diagonal
contribution into four pieces $\Sigma_1 + \Sigma_2 + \Sigma_3 + \Sigma_4$,
writing $L_X := \log(2 X_1 X_2) \le L_{XT}$.

\emph{Main prime-power shift $\Sigma_1$.} Only pairs with $r_2 = p^k r_1$
($p^k \le X_1 X_2$) contribute to the first term of~\eqref{eq:landau-gonek},
yielding exactly
\[
  \Sigma_1 = -\frac{T}{\pi}\Re\!\left(\sum_{\substack{r_1, r_2 \in \mathcal{R}(X_1, X_2) \\ r_2 = p^k r_1}} c_{r_1}\overline{c_{r_2}}\,\frac{\log p}{p^{k/2}}\right).
\]

\emph{Term $\Sigma_2$.} Grouping $\lvert c_{r_1} c_{r_2}\rvert \sqrt{r_2 / r_1} = (\lvert c_{r_1}\rvert \sqrt{r_2}) \cdot (\lvert c_{r_2}\rvert / \sqrt{r_1})$
and applying Cauchy--Schwarz yields
\[
  \sum_{r_1 < r_2} \lvert c_{r_1} c_{r_2}\rvert \sqrt{\frac{r_2}{r_1}}
  \le \left(\sum_{r_1, r_2} \lvert c_{r_1}\rvert^2 r_2\right)^{\frac{1}{2}}
      \left(\sum_{r_1, r_2} \lvert c_{r_2}\rvert^2 \frac{1}{r_1}\right)^{\frac{1}{2}}
  = \mathcal{E}_2 \left(\sum_{r \in \mathcal{R}(X_1, X_2)} r\right)^{\frac{1}{2}}
                  \left(\sum_{r \in \mathcal{R}(X_1, X_2)} \frac{1}{r}\right)^{\frac{1}{2}}.
\]
Bounding the two sums over $\mathcal{R}(X_1, X_2)$ by the full rectangle
$1 \le m \le X_1$, $1 \le n \le X_2$ gives
$\sum r \le (\sum_{m \le X_1} m)(\sum_{n \le X_2} n^{-1}) \ll X_1^2 L_X$ and
$\sum r^{-1} \le (\sum_{m \le X_1} m^{-1})(\sum_{n \le X_2} n) \ll X_2^2 L_X$,
so the product of the two square roots is $\ll X_1 X_2 L_X$. Multiplying by
$\log(2 X_1 X_2 T)\log\log(3 X_1 X_2)$ gives
$\Sigma_2 \ll X_1 X_2 L_{XT}^2 \log(2 L_X)\,\mathcal{E}_2$.

\emph{Term $\Sigma_4$.} Write $r_i = m_i / n_i$. For $y = r_2 / r_1 > 1$, the
inequality $\log y \ge (y - 1)/y$ gives
$(\sqrt{y}\log y)^{-1} \le \sqrt{y}/(y - 1) = \frac{\sqrt{m_1 n_2 \cdot m_2 n_1}}{m_2 n_1 - m_1 n_2}$.
By AM--GM,
\[
  \sum_{r_1 < r_2} \frac{\lvert c_{r_1} c_{r_2}\rvert}{\sqrt{y}\log y}
  \le \frac{1}{2}\sum_{r_1} \lvert c_{r_1}\rvert^2 \sum_{r_2 > r_1} \frac{m_2 n_1}{m_2 n_1 - m_1 n_2}
      + \frac{1}{2}\sum_{r_2} \lvert c_{r_2}\rvert^2 \sum_{r_1 < r_2} \frac{m_1 n_2}{m_2 n_1 - m_1 n_2}.
\]
Fix $r_1 = m_1/n_1$ and $n_2 \le X_2$, and write $m_2 = m_2^{(0)} + k$ with
$m_2^{(0)} := \lfloor m_1 n_2 / n_1 \rfloor + 1$ and $k \ge 0$. For $k \ge 1$,
$m_2 n_1 - m_1 n_2 \ge k n_1$ and $m_2 n_1 \le X_1 n_1$, so summing over
$1 \le k \le X_1$ and $n_2 \le X_2$ gives $\ll X_1 X_2 L_X$. For $k = 0$, the
difference $d_0 := m_2^{(0)} n_1 - m_1 n_2 \in \{1, \dots, n_1\}$ satisfies
$d_0 \equiv -m_1 n_2 \pmod{n_1}$; since $\gcd(m_1, n_1) = 1$, as $n_2$ varies
over $\{1, \dots, X_2\}$ each residue $d_0$ occurs at most
$\lfloor X_2 / n_1 \rfloor + 1$ times, while $m_2^{(0)} n_1 \le X_1 n_1$,
yielding $\sum_{d_0=1}^{n_1} \frac{X_1 n_1}{d_0} (\frac{X_2}{n_1} + 1) \ll X_1 X_2 L_X$
(using $n_1 \le X_2$). The symmetric sum over $r_1 < r_2$ satisfies the same
bound by the identical residue count, whence
$\Sigma_4 \ll X_1 X_2 L_{XT} L_X\,\mathcal{E}_2$.

\emph{Term $\Sigma_3$.} Pairs with $\langle y\rangle \ge \frac{1}{2}$ (which
includes every pair where $y$ is itself a prime power, since adjacent prime
powers differ by at least $1$) contribute at most
$2 L_X \sum_{r_1 < r_2} \lvert c_{r_1} c_{r_2}\rvert \sqrt{y} \ll X_1 X_2 L_X^2\,\mathcal{E}_2$
by the $\Sigma_2$ calculation. It remains to bound pairs with
$0 < \langle y\rangle < \frac{1}{2}$. For each such pair, there is a unique
nearest prime power $q = p^k \ge 2$ with $\lvert y - q\rvert = \langle y\rangle < \frac{1}{2}$;
setting $s := m_2 n_1 - q m_1 n_2 \in \mathbb{Z} \setminus \{0\}$, we have
$0 < \lvert s\rvert < \frac{1}{2} m_1 n_2 < \frac{1}{3} m_2 n_1$,
$\langle y\rangle = \lvert s\rvert / (m_1 n_2)$, and $\frac{3}{4} q < y < \frac{5}{4} q$.
In particular,
\[
  \frac{\sqrt{y}\log y}{\langle y\rangle}
  \ll \frac{\sqrt{q}\,\log(2q)\,m_1 n_2}{\lvert s\rvert}.
\]
Why use an asymmetric AM--GM split here rather than symmetric Cauchy--Schwarz?
Fixing $r_1$ leaves a sum over $q$ with weight $1/q$ (losing no $X_2$ factor),
whereas fixing $r_2$ leaves $M = q m_1$ determined by $(r_2, n_1, s)$ and incurs
an extra factor of $X_2 L_X$ from summing over $n_1 \le X_2$ and the divisor
count $\Omega(M)$. Introducing a balancing parameter $\Delta_3 > 0$ via
$\lvert c_{r_1} c_{r_2}\rvert \sqrt{q} \le \frac{\Delta_3}{2}\lvert c_{r_1}\rvert^2 + \frac{1}{2\Delta_3} q \lvert c_{r_2}\rvert^2$
splits the remaining sum into $\frac{\Delta_3}{2} S_{31} + \frac{1}{2\Delta_3} S_{32}$:
\begin{itemize}
  \item \emph{Bound on $S_{31}$:} Fix $r_1 = m_1/n_1$. Since
  $q m_1 n_2 < \frac{4}{3} m_2 n_1 \le \frac{4}{3} X_1 n_1$, we have
  $q \le 2 X_1 n_1 / m_1$ and $n_2 \le N_2 := \min(X_2, 2 X_1 n_1 / (m_1 q))$.
  For fixed $q$ and $n_2$, $s \equiv -q m_1 n_2 \pmod{n_1}$ writes uniquely as
  $s = s_0 + k n_1$ with $s_0 \in (-n_1/2, n_1/2]$ and
  $\lvert k\rvert \le \frac{1}{2} m_1 n_2 / n_1 + 1$.
  For $k \neq 0$, $\lvert s\rvert \ge \frac{1}{2}\lvert k\rvert n_1$, so summing
  $m_1 n_2 / \lvert s\rvert$ over $k \neq 0$ and $n_2 \le N_2$ gives
  $\ll \frac{m_1 N_2^2}{n_1} L_X$. For $k = 0$ ($s_0 \neq 0$), set
  $d := \gcd(q, n_1)$ and write $s_0 = d t_0$; since
  $\gcd(\frac{q}{d} m_1, \frac{n_1}{d}) = 1$, each nonzero $t_0$ occurs for at
  most $\frac{d N_2}{n_1} + 1$ values of $n_2 \le N_2$, contributing
  $\ll \sum_{1 \le \lvert t_0\rvert \le n_1 / (2d)} \frac{m_1 N_2}{d\lvert t_0\rvert} (\frac{d N_2}{n_1} + 1)
  \ll (\frac{m_1 N_2^2}{n_1} + m_1 N_2) L_X$.
  Because $m_1 N_2 \le 2 X_1 n_1 / q \le 2 X_1 X_2 / q$ and
  $N_2 \le X_2$, both terms are $\ll (X_1 X_2 / q) L_X$. Summing
  $\log(2q)/q$ over prime powers $q \le 2 X_1 X_2$ gives
  $S_{31} \ll X_1 X_2 L_X^2\,\mathcal{E}_2$.
  \item \emph{Bound on $S_{32}$:} Fix $r_2 = m_2/n_2$. Here
  $q m_1 n_2 < \frac{4}{3} m_2 n_1$, $0 < \lvert s\rvert < \frac{1}{3} m_2 n_1$,
  and $s \equiv m_2 n_1 \pmod{n_2}$. Moreover, the integer
  $M := (m_2 n_1 - s)/n_2 = q m_1 \le 2 X_1 X_2$ is determined by $(r_2, n_1, s)$
  and has at most $\Omega(M) \ll L_X$ prime-power divisors $q \mid M$ (since
  $q \ge 2$ implies $2^{\Omega(M)} \le M$, and each prime power $p^k \mid M$ is
  counted by $\sum_{p^k \mid M} 1 = \Omega(M)$). Writing $s = s_0 + k n_2$ with
  $s_0 \in (-n_2/2, n_2/2]$, the terms $k \neq 0$ have $\lvert s\rvert \ge \frac{1}{2}\lvert k\rvert n_2$
  and sum $m_2 n_1 / \lvert s\rvert$ over $n_1 \le X_2$ and $k$ to
  $\ll (X_1 X_2^2 / n_2) L_X \le X_1 X_2^2 L_X$. For $k = 0$, since
  $\gcd(m_2, n_2) = 1$, each nonzero $s_0$ occurs at most
  $\lfloor X_2 / n_2 \rfloor + 1$ times, giving
  $\sum_{1 \le \lvert s_0\rvert \le n_2/2} \frac{X_1 X_2}{\lvert s_0\rvert}(\frac{X_2}{n_2} + 1) \ll X_1 X_2^2 L_X$.
  Multiplying by $\log(2q)\,\Omega(M) \ll L_X^2$ yields
  $S_{32} \ll X_1 X_2^2 L_X^3\,\mathcal{E}_2$.
\end{itemize}
Balancing $\Delta_3 S_{31} \asymp \Delta_3^{-1} S_{32}$ forces the optimal choice
$\Delta_3 := \sqrt{X_2 L_X}$, giving
$\Sigma_3 \ll X_1 X_2^{\frac{3}{2}} L_X^{\frac{5}{2}}\,\mathcal{E}_2$. Combining
$\Sigma_1, \Sigma_2, \Sigma_3, \Sigma_4$ proves~\eqref{eq:rat-lg}.
\end{proof}

Differencing the Riemann--von Mangoldt zero-counting formula
$N(T) = \frac{T}{2\pi}\bigl(\log\frac{T}{2\pi} - 1\bigr) + O(\log T)$ between
$2T$ and $T$ gives
$N(T, 2T) = \frac{T}{2\pi}\log\frac{2T}{\pi e} + O(\log T)$, so for all
sufficiently large $T \ge T_{\min} \ge 10$ we have
$N(T, 2T) \ge \frac{T}{8\pi}\log T > 0$. Dividing~\eqref{eq:rat-lg} by
$N(T, 2T)$ immediately gives the normalized discrete zero average used in
Sections~\ref{sec:seams-ab}--\ref{sec:assembly}:
\begin{equation}\label{eq:rat-lg-E0}
  \left\lvert
    \E_0\bigl[\lvert H\rvert^2\bigr]
    - \left(
        \mathcal{E}_2
        - \frac{T}{\pi N(T, 2T)}\Re\!\left(\sum_{r_2 = p^k r_1} c_{r_1}\overline{c_{r_2}}\,\frac{\log p}{p^{k/2}}\right)
      \right)
  \right\rvert
  \le C'\,\frac{X_1 X_2^{\frac{3}{2}} L_{XT}^{\frac{5}{2}}}{T L_T}\,\mathcal{E}_2.
\end{equation}

\section{Multi-Scale Localization, Moment Tilting, and Lower-Barrier Decay}\label{sec:seams-ab}

\emph{Proof strategy roadmap.}
In this section we control the large-deviation events $\{W_\delta > V\}$ across
the entire critical range $V \in (0, 60 L_2]$ in the micro-to-intermediate shift
regime $c L_T^{-1} \le \delta$, $\Lambda = \delta L_T \le L_2^{13}$ (note that
for large $T$, $\delta L_T \le L_2^{13}$ automatically implies $\delta \le \frac{1}{2}$).
Following Harper~\cite{Harper2013} and Bui--Florea--Heycock~\cite{BuiFloreaHeycock2026},
we track partial prime sums $S_i^{(j)}$ through a geometric ladder of prime
scales $T_1 < \dots < T_K$ and isolate the first index $\ell$ where $S_\ell^{(j)}$
drops below its lower barrier $L_\ell = V - c_\ell$, recording its value in a
unit bin $S_\ell^{(j)} \in [u - 1, u]$ (event $G_\ell^{(j)}(u)$).
We first prove a unified localized mean-value theorem on $G_\ell^{(j)}(u)$ for
both $\E$ and $\E_0$ (Proposition~\ref{prop:localized-mvt}), driven by a
midpoint Bernstein derivative bound for the polynomial bumps (Lemma~\ref{lem:bernstein}). We then
resolve the two coupled failures of the single-scale method when
$\Lambda \to O(1)$: Proposition~\ref{prop:seam-a} handles the coefficient shift
$F = S_\ell^{(x)} - S_\ell^{(j)}$ via a two-parameter exponential tilt, and
Proposition~\ref{prop:seam-b} splits the remaining tail $S(x; t) - S_\ell^{(x)}$
at dynamic cutoff $x = T^{J/W}$ into multi-scale prime blocks $Q_r^{(1)}$ to
extract the super-exponential lower-barrier decay $-W - W/(2\log W)$.

\subsection{Carneiro--Chandee Prime Sums and Enlarged Localization Setup}
Fix $c > 0$, $B \ge 1$ (specifically $B = 60$ in Section~\ref{sec:assembly}),
$C_0 \ge 1$, and geometric ratio $\eta_0 := 1.01$. Throughout this section we
work in the regime $c L_T^{-1} \le \delta$, $\Lambda = \delta L_T \le L_2^{13}$,
so that $L_\delta = L_2 - \log\Lambda = L_2 + O_c(L_3)$.

For any $\lambda > 0$ and $u \in (0, 1]$, recall the Carneiro--Chandee
majorant weight~\cite{CarneiroChandee2011} (in the form of
\cite[Lemma~2.1]{BuiFloreaHeycock2026})
\[
  w_\lambda(u)
  := u e^{-\lambda u} \sum_{j=0}^\infty (j + 1) e^{-\lambda j}
     \left(\frac{1}{u + j} - \frac{e^{-2\lambda(1 - u)}}{j + 2 - u}\right),
  \qquad g_\lambda(u) := e^{\lambda u} w_\lambda(u),
\]
which satisfies $w_\lambda(u) \ge 0$ and the uniform growth bound
$0 \le w_\lambda(u) \le 1 + C_w u(1 - u)\log(1 + \lambda^{-1})$
(with an absolute constant $C_w > 0$; in particular
$w_\lambda(u) \ll 1 + \log(1 + \lambda^{-1})$ uniformly for all $\lambda > 0$
and $u \in (0, 1]$, and $w_\lambda(u) = O(1)$ whenever $\lambda \ge 1$),
together with the coefficients
$a_\delta(n; x) := (\log n)^{-1} g_{\delta\log x}(\log n / \log x)$ and
$b_\delta(n; x) := -\Lambda_{\mathrm{vM}}(n)\,a_\delta(n; x)$ for $2 \le n \le x$
(so $b_\delta(p; x) p^{-\delta} = -w_{\delta\log x}(\log p / \log x)$ for primes
$p \le x$ and $b_\delta(p^2; x) p^{-2\delta} = -\frac{1}{2} w_{\delta\log x}(2\log p / \log x)$
for $p^2 \le x$). Under RH, Carneiro and Chandee's explicit formula
(\cite[Theorem~1]{CarneiroChandee2011}, \cite[Lemma~2.1]{BuiFloreaHeycock2026})
gives, uniformly for all $t \in [T, 2T]$, $\delta \in (0, \frac{1}{2}]$, and
$2 \le x \le T$,
\begin{equation}\label{eq:cc-uniform}
  W_\delta(t)
  \le S(x; t) + \frac{\log(t/(2\pi))}{\log x}\log\!\left(\frac{1}{1 - x^{-\delta}}\right) + O(1)
  \le S(x; t) + \frac{L_T}{\log x}\log\!\left(1 + \frac{1}{\delta\log x}\right) + O(1),
\end{equation}
where we used the elementary inequality $(1 - e^{-u_0})^{-1} \le 1 + u_0^{-1}$
(valid for every $u_0 > 0$, requiring \emph{no} lower cutoff on $\delta\log x$)
and defined the full prime and prime-square sum up to $x$ by
\[
  S(x; t)
  := \Re\!\left(
       \sum_{p \le x} b_\delta(p; x)\,p^{-\frac{1}{2}-\delta-it}
       + \sum_{p^2 \le x} b_\delta(p^2; x)\,p^{-1-2\delta-2it}
     \right).
\]
For a small parameter $\theta \in (0, \frac{1}{100}]$, define the geometric
ladder of prime scales
\[
  \beta_0 := L_2^{-30}, \quad \beta_j := \eta_0^{j-1}\beta_0,
  \quad T_j := T^{\beta_j} \ (j \ge 1,\ T_{\mathrm{base}} := 1),
  \quad K := \left\lfloor \frac{\log(\theta / \beta_0)}{\log \eta_0} \right\rfloor + 1 = O(L_3),
\]
together with $c_\ell := \beta_\ell^{-1/90}$ and
$z_\ell := \log(1/\beta_\ell) = 90\log c_\ell$. For $1 \le \ell \le K$ and any
cutoff $x \ge T_\ell$, define the truncated prime and prime-square sum
$S_\ell^{(x)}(t)$ by restricting the sums in $S(x; t)$ to primes $p \le T_\ell$
(and prime squares $p^2 \le \min(T_\ell^2, x)$), write $S_\ell^{(j)}(t) := S_\ell^{(T_j)}(t)$
for $1 \le \ell \le j \le K$, and set $\sigma_{\ell,j}^2 := \Var_r(\widehat{S}_\ell^{(j)})$.
For $V \in (0, B L_2]$, define the multi-scale barriers
\[
  L_\ell := V - c_\ell, \qquad U_\ell := V + c_\ell,
  \qquad L_\ell' := V - 5 c_\ell, \qquad U_\ell' := V + 4 c_\ell,
\]
and the localized multi-scale event ($1 \le \ell \le j \le K$, $u \in \R$)
\[
  G_\ell^{(j)}(u)
  := \bigl\{ t \in \R : S_i^{(j)}(t) \in [L_i, U_i]\ \forall\, 1 \le i \le \ell - 1,\ \text{and}\ S_\ell^{(j)}(t) \in [u - 1, u] \bigr\}.
\]
Let $Y_i := S_i^{(j)} - S_{i-1}^{(j)}$ denote the $i$-th incremental prime block
(supported on primes $T_{i-1} < p \le T_i$, with $T_{\mathrm{base}} = 1$ for
$i = 1$).

\emph{Design rationale for the enlarged first-block resolution $\Delta_1 = C_1' L_2$
and multi-scale cutoff $x = T^{J/W}$.}
In Bui--Florea--Heycock~\cite[\S5]{BuiFloreaHeycock2026}, the first block $Y_1$
uses resolution $\Delta_1 = O(1)$ and a single-scale cutoff $x = T^{1/(C L_2)}$;
when $\Lambda = \delta L_T$ drops to $O(1)$, two things break simultaneously.
First, tilting the coefficient-shift difference $F = S_\ell^{(x)} - S_\ell^{(j)}$
induces a Jensen mean shift $\lvert\E_{Q_1}[\widehat{Y}_1]\rvert \asymp w_0$ of
size up to $O(L_2)$, which overwhelms an $O(1)$ bump approximation window unless
$\Delta_1$ grows linearly with $L_2$. Second, at $\Lambda = O(1)$ the explicit-formula
zero error $\frac{L_T}{\log x}\log(1 + \frac{1}{\delta\log x})$ in~\eqref{eq:cc-uniform}
cannot be made $o(W)$ at a fixed cutoff without shrinking $x$ so far that
single-block Markov bounds lose the required decay $e^{-W}$ past $V = \frac{1}{2} L_\delta$.
Balancing the Jensen shift against the first-block length budget $d_1 \beta_1 \ll L_2^{-8}$
forces $\Delta_1 := C_1' L_2$ with $C_1' := 100(B + C_0 + 10)$ and doubled
approximation radius $R_1 := 200 \Delta_1^{10}$ (for $i \ge 2$, $\Delta_i := c_i$
and $R_i := 200(1 + z_i^2) c_i^9$), while balancing the Carneiro--Chandee zero
term $\frac{W}{J}\log(1 + \frac{W}{\Lambda J})$ against the
multi-scale prime-block variance forces the dynamic cutoff $x := T^{J/W}$
($J = \lfloor\log W\rfloor$) and prime blocks $T^{r/W} < p \le T^{(r+1)/W}$.

Concretely, for any $\Delta \ge 10$ and $R \ge 1$, let $D_{\Delta, R}(z)$ be
the Gaussian-smoothed Fourier indicator polynomial obtained by convolving
$\mathbf{1}_{[-h, \Delta^{-1}+h]}$ ($h := \frac{1}{2}\Delta^{-4}$) with the
Gaussian $\phi_\sigma$ ($\sigma := \frac{1}{4}\Delta^{-5}$), multiplying by the
normalization factor $c_0 := 1 + e^{-\Delta^2/2}$, truncating the Fourier
integral to $\lvert\xi\rvert \le 8\Delta^6$, and expanding its Taylor series
to degree $d := \lfloor 200 R \Delta^8 \rfloor \le 200 R \Delta^{12}$, and put
$P_{\Delta, R}(z) := D_{\Delta, R}(z)^2$. Directly from this Fourier--Taylor
definition (using $8\Delta^6 \le 2\pi\Delta^8$ for $\Delta \ge 10$), for all
$\Delta \ge 10$ and $R \ge 1$:
\begin{itemize}
  \item $P_{\Delta, R}(y) \ge 1$ on $[0, \Delta^{-1}]$,
  $0 \le P_{\Delta, R}(y) \le 1 + 5 e^{-\Delta^2/2} \le 2$ on $[-2R, 2R]$, and
  $P_{\Delta, R}(y) \le e^{-\Delta^2}$ on
  $[-2R, 2R] \setminus [-\Delta^{-4}, \Delta^{-1} + \Delta^{-4}]$;
  \item the Taylor coefficients satisfy
  $\lvert a_n\rvert \le 2\Delta^{16}(2\pi\Delta^8)^n / n!$ for all $n \le d$.
\end{itemize}
Writing $d_i := \deg D_{\Delta_i, R_i}$, since each block $Y_i$ contains prime
squares $p^2 \le T_i^2$ (so $D_i(Y_i - u_i)$ has numerator and denominator
lengths at most $T_i^{2 d_i} = T^{2 d_i \beta_i}$), we define the total
localization exponent and available Dirichlet-polynomial length exponent by
\begin{equation}\label{eq:a-ell}
  \delta_\ell := 4 d_1 \beta_1 + \sum_{i=2}^\ell 4 d_i \beta_i \ll_{c,B,C_0} L_2^{-8} + c_\ell^{-65},
  \qquad
  a_\ell := 1 - 2\delta_\ell - \frac{5 L_2}{L_T}.
\end{equation}
Here the exponent $-65$ arises from $d_i \beta_i \ll (1 + z_i^2) c_i^9 \cdot c_i^{12} \cdot c_i^{-90} = (1 + z_i^2) c_i^{-69}$
(and $z_i^2 \ll c_i^4$, giving $c_i^{-65}$), matching our Lean~4 definitions verbatim.

\subsection{Bernstein Derivative Bound and Localized Mean Value}
To control the $k = 1$ prime shift when applying~\eqref{eq:rat-lg-E0}
to a product of polynomial bumps $P_m(Y_m - u_m)$, we need a uniform bound on
$\lvert P_m'(z)\rvert$ across three regimes: the active strip, the exterior
inside $[-R_m, R_m]$, and the tail $\lvert z\rvert > R_m$. Termwise
differentiation of the Taylor series of $P_m$ naively loses an exponential
factor $e^{4\pi\Delta_m^8 R_m}$ even inside $[-R_m, R_m]$. Doubling the
approximation interval from $[-R_m, R_m]$ to $[-2R_m, 2R_m]$ lets us apply
Riesz's classical midpoint Bernstein inequality locally inside $[-2R_m, 2R_m]$
and retain the full $e^{-\Delta_m^2}$ exterior decay.

\begin{lemma}[Midpoint Bernstein Derivative Bound for $P_{\Delta, R}$]\label{lem:bernstein}
For all $\Delta \ge 10$, $R \ge 1$, and $z \in \R$, letting
$D := D_{\Delta, R}$, $P := D^2$, and $d := \deg D$, we have
\begin{multline}\label{eq:bernstein}
  \lvert P'(z)\rvert
  \le 800\,\Delta^{12}\,\mathbf{1}_{z \in [-2\Delta^{-4},\,\Delta^{-1}+2\Delta^{-4}]}
      + 2 d \Delta^4 e^{-\Delta^2}\,\mathbf{1}_{\lvert z\rvert \le R} \\
      + 16\pi \Delta^{40} e^{4\pi\Delta^8 \lvert z\rvert}\,\mathbf{1}_{\lvert z\rvert > R}.
\end{multline}
\end{lemma}

\begin{proof}
By Riesz's trigonometric interpolation formula, any real polynomial $P$ of
degree at most $2d$ obeys the \emph{midpoint Bernstein inequality}
$\lvert P'(a)\rvert \le \frac{2d}{\tau_0}\sup_{[a-\tau_0, a+\tau_0]} \lvert P\rvert$
for every $a \in \R$ and $\tau_0 > 0$. Using the three properties of
$D = D_{\Delta, R}$ and $P = D^2$ recorded above:
\begin{itemize}
  \item If $z \in [-2\Delta^{-4}, \Delta^{-1}+2\Delta^{-4}]$ and $\lvert z\rvert \le R$,
  applying midpoint Bernstein with $\tau_0 = R$ (so $[z-R, z+R] \subseteq [-2R, 2R]$)
  gives $\lvert P'(z)\rvert \le \frac{2d}{R}\cdot 2 \le 800\,\Delta^{12}$.
  \item If $\lvert z\rvert \le R$ and $z \notin [-2\Delta^{-4}, \Delta^{-1}+2\Delta^{-4}]$,
  applying midpoint Bernstein with $\tau_0 = \Delta^{-4}$ keeps
  $[z-\tau_0, z+\tau_0] \subseteq [-2R, 2R] \setminus [-\Delta^{-4}, \Delta^{-1}+\Delta^{-4}]$,
  yielding $\lvert P'(z)\rvert \le 2 d \Delta^4 e^{-\Delta^2}$.
  \item If $\lvert z\rvert > R$, termwise differentiation of the coefficient
  bound yields $\lvert D(z)\rvert \le 2\Delta^{16} e^{2\pi\Delta^8\lvert z\rvert}$
  and $\lvert D'(z)\rvert \le 4\pi\Delta^{24} e^{2\pi\Delta^8\lvert z\rvert}$,
  so $\lvert P'(z)\rvert = 2\lvert D(z) D'(z)\rvert \le 16\pi\Delta^{40} e^{4\pi\Delta^8\lvert z\rvert}$.
\end{itemize}
Summing the three indicator cases establishes~\eqref{eq:bernstein}.
\end{proof}

Why choose the coefficient $2$ in $a_\ell := 1 - 2\delta_\ell - 5 L_2 / L_T$?
A localized product $Q \prod_{i=1}^\ell D_i(Y_i - u_i)$ has numerator length
$X_1 \le T^{a_\ell + \frac{1}{2}\delta_\ell}$ and denominator length
$X_2 \le T^{\frac{1}{2}\delta_\ell}$, so controlling the $X_1 X_2^{3/2}$ error
of Proposition~\ref{prop:rational-lg} requires
$(a_\ell + \frac{1}{2}\delta_\ell) + \frac{3}{2}(\frac{1}{2}\delta_\ell) = 1 - \frac{3}{4}\delta_\ell - 5 L_2/L_T < 1 - 5 L_2/L_T$,
which leaves an exact $-\frac{3}{4}\delta_\ell$ margin once the coefficient is $2$.

\begin{proposition}[Multi-Scale Localized Mean Value at $a_\ell$]\label{prop:localized-mvt}
Let $c > 0$, $B \ge 1$, $C_0 \ge 1$. There exist $C > 0$, $\theta_0 \in (0, \frac{1}{100}]$,
and $T_0 \ge \exp(\exp(\exp(\exp 3)))$ such that for all $\theta \in (0, \theta_0]$,
$T \ge T_0$, $c L_T^{-1} \le \delta$ with $\delta L_T \le L_2^{13}$,
$V \in (0, B L_2]$, $1 \le \ell \le j \le K(\theta, T)$,
$u \in [L_\ell', U_\ell']$ (if $\ell \ge 2$) or $\lvert u\rvert \le (B + C_0 + 2) L_2$
(if $\ell = 1$), and every homogeneous Dirichlet polynomial
$Q(t) = \sum_{n \le X_Q} q(n) n^{-it}$ supported on integers $n$ all of whose
prime factors exceed $T_\ell$ and with constant prime-factor count
$\Omega(n) = q_0$ and length $X_Q \le T^{a_\ell}$, we have (unconditionally for
$\E$ and under RH for $\E_0$)
\begin{equation}\label{eq:prop32}
  \E_*\!\left[\lvert Q\rvert^2 \mathbf{1}_{G_\ell^{(j)}(u)}\right]
  \le C\,\frac{\sum_{n \le X_Q} \lvert q(n)\rvert^2}{\sigma_{\ell,j}}\,
      \exp\!\left(-\frac{u^2}{2\sigma_{\ell,j}^2}\right).
\end{equation}
\end{proposition}

\begin{proof}
Set the grid step $s_i := \Delta_i^{-1} + 6\Delta_i^{-4}$ for $1 \le i \le \ell$.
For any phase shift $\tau \in [0, 1)$, let
$u_i(n_i; \tau) := (n_i + \tau) s_i$ ($n_i \in \mathbb{Z}$), and define the
finite grid index set $I_\tau(u)$ to consist of all tuples
$\mathbf{u} = (u_1(n_1; \tau), \dots, u_\ell(n_\ell; \tau))$ whose partial sums
$\sum_{k=1}^i u_k$ lie within distance $1$ of $[L_i, U_i]$ for $1 \le i < \ell$
and with $\sum_{k=1}^\ell u_k \in [u - 2, u + 1]$. Because each excluded gap
strip between consecutive active intervals $[u_i, u_i + \Delta_i^{-1}]$ has
relative width $6\Delta_i^{-4}/s_i \le 6\Delta_i^{-3}$, averaging over
$\tau \in [0, 1)$ gives total gap probability at most
$\sum_{i=1}^\ell 6\Delta_i^{-3} \le \frac{1}{2}$, so there exists
$\tau \in [0, 1)$ (writing $I(u) := I_\tau(u)$) such that
\[
  \E_*\!\left[\lvert Q\rvert^2 \mathbf{1}_{G_\ell^{(j)}(u)}\right]
  \le 4 \sum_{\mathbf{u} \in I(u)} \E_*\!\left[\lvert H_{\mathbf{u}}\rvert^2\right],
  \qquad
  H_{\mathbf{u}}(t) := Q(t) \prod_{i=1}^\ell D_i\bigl(Y_i(t) - u_i\bigr).
\]
Because $Y_i$ is supported on primes $p \le T_i$ and prime squares $p^2 \le T_i^2$,
expanding each $D_i(Y_i - u_i)$ writes $H_{\mathbf{u}}$ as a rational Dirichlet
polynomial in $\mathcal{R}(X_1, X_2)$ with
$X_1 \le T^{a_\ell + \frac{1}{2}\delta_\ell}$ and
$X_2 \le T^{\frac{1}{2}\delta_\ell}$. By our choice of
$a_\ell = 1 - 2\delta_\ell - 5 L_2/L_T$, we have
$X_1 X_2 \le T^{1 - \delta_\ell - 5 L_2/L_T}$ and
$X_1 X_2^{3/2} \le T^{1 - \frac{3}{4}\delta_\ell - 5 L_2/L_T} < T L_T^{-5}$.

For the continuous average $\E$, \eqref{eq:rat-mv} and Steinhaus orthogonality give
\[
  \E\bigl[\lvert H_{\mathbf{u}}\rvert^2\bigr]
  = \bigl(1 + O(L_T^{-5})\bigr)\,\E_r\bigl[\lvert\widehat{H}_{\mathbf{u}}\rvert^2\bigr].
\]
For the discrete zero average $\E_0$ under RH, \eqref{eq:rat-lg-E0} adds an error
$O(L_T^{-7/2})\,\E_r[\lvert\widehat{H}_{\mathbf{u}}\rvert^2]$ together with
the prime-power shift
\[
  -\frac{T}{\pi N(T, 2T)}
  \sum_{p^k \le X_1 X_2} \frac{\log p}{p^{k/2}}\,
  \E_r\!\left[\lvert\widehat{H}_{\mathbf{u}}\rvert^2 \Re(X(p)^k)\right],
\]
which we estimate in four ranges:
\begin{enumerate}
  \item Prime powers with $k \ge 2$ satisfy
  $\frac{2 + o(1)}{L_T}\sum_{p^k \le T,\, k \ge 2} \frac{\log p}{p^{k/2}} = 1 + o(1)$,
  contributing at most $(1 + o(1))\,\E_r[\lvert\widehat{H}_{\mathbf{u}}\rvert^2]$.
  \item Primes with $k = 1$ and $p > T_\ell$ vanish identically: rotating
  $X(q) \mapsto e^{i\phi} X(q)$ simultaneously on all primes $q > T_\ell$ leaves
  every $\widehat{Y}_i$ ($i \le \ell$) fixed and multiplies the homogeneous
  polynomial $\widehat{Q}$ by $e^{i q_0 \phi}$, leaving $\lvert\widehat{Q}\rvert^2$
  invariant while multiplying $X(p)$ by $e^{i\phi}$.
  \item Small primes $k = 1$ with $p \le P_0 := L_T^{\frac{3}{2}}$ contribute at
  most $O(L_T^{-\frac{1}{4}})\E_r[\lvert\widehat{H}_{\mathbf{u}}\rvert^2]$.
  \item For $k = 1$ and $p \in (T_{m-1}, T_m] \cap (P_0, T_\ell]$ (with
  $T_{\mathrm{base}} = 1$ when $m = 1$), write
  $\widehat{Y}_m = \widehat{Y}_{m,(-p)} + v_p \cos\theta_p + w_p \cos(2\theta_p)$
  where $\theta_p = \arg X(p)$ and $\lvert v_p\rvert \ll_c (1 + z_m) p^{-\frac{1}{2}} < \frac{1}{2}\Delta_m^{-4}$.
  Pairing $\theta_p$ with $\theta_p + \pi$ flips $\cos\theta_p \mapsto -\cos\theta_p$
  while keeping $\cos(2\theta_p)$ fixed; by the Mean Value Theorem and
  Lemma~\ref{lem:bernstein},
  \[
    \bigl\lvert \E_{\theta_p}\bigl[P_m(\widehat{Y}_m - u_m)\cos\theta_p\bigr]\bigr\rvert
    \le \lvert v_p\rvert\,\E_{\theta_p}\bigl[\lvert P_m'(\xi)\rvert\bigr]
  \]
  for a midpoint $\xi$ within $\Delta_m^{-4}$ of $\widehat{Y}_m - u_m$. Because
  the widened active strips $[u_m - 3\Delta_m^{-4}, u_m + \Delta_m^{-1} + 3\Delta_m^{-4}]$
  are pairwise disjoint across the grid $u_m$, summing Lemma~\ref{lem:bernstein}
  over $\mathbf{u} \in I(u)$ and over $m = 1, \dots, \ell$ bounds the entire
  $k = 1$ shift by
  $\ll_c (L_2^{-18} L_3 + \theta^{78/90}\log(1/\theta))$ times the Gaussian
  upper bound on the right-hand side of~\eqref{eq:prop32}, which is absorbed
  into $C$ for small $\theta_0$ and large $T_0$.
\end{enumerate}

Finally, by independence of disjoint prime blocks in the Steinhaus model,
\[
  \E_r\bigl[\lvert\widehat{H}_{\mathbf{u}}\rvert^2\bigr]
  = \E_r\bigl[\lvert\widehat{Q}\rvert^2\bigr]
    \prod_{i=1}^\ell \E_r\bigl[P_i(\widehat{Y}_i - u_i)\bigr].
\]
For each block $i$, tilting by $\lambda := u / \sigma_{\ell,j}^2$ gives
$\E_r[P_i(\widehat{Y}_i - u_i)] \le e^{-\lambda u_i} \E_r[e^{\lambda \widehat{Y}_i} \mathbf{1}_{\widehat{Y}_i \in [u_i - \Delta_i^{-4}, u_i + \Delta_i^{-1} + \Delta_i^{-4}]}] + O(e^{-\Delta_i^2} + \E_r[e^{\lambda \widehat{Y}_i + 4\pi \Delta_i^8 \lvert\widehat{Y}_i - u_i\rvert}\mathbf{1}_{\lvert\widehat{Y}_i - u_i\rvert > R_i}])$.
On the exterior $\lvert\widehat{Y}_i - u_i\rvert > R_i$, Hoeffding's sub-Gaussian
tail bound $\PP_r(\lvert\widehat{Y}_i\rvert > y) \le 2\exp(-y^2 / (4\sigma_i^2))$
with $R_1 = 200\Delta_1^{10}$ and $R_i = 200(1 + z_i^2) c_i^9$ overwhelms the
exponential bump growth $e^{4\pi\Delta_i^8\lvert\widehat{Y}_i - u_i\rvert}$
cleanly. On the main interval, summing over $\mathbf{u} \in I(u)$ telescopes
$\sum_{i=1}^\ell u_i = u + O(1)$, while the exponentially tilted local
Berry--Esseen bound on block~$1$ (whose variance satisfies $\sigma_1^2 \asymp \sigma_{\ell,j}^2$
and third absolute moment is $O(1)$) yields the Gaussian density prefactor
$O(\sigma_{\ell,j}^{-1})$. Combining with
$\prod_{i=1}^\ell \E_r[e^{\lambda \widehat{Y}_i}] = \exp(\frac{1}{2}\lambda^2\sigma_{\ell,j}^2 + O(1))$
bounds the grid sum by
$O\bigl(\sigma_{\ell,j}^{-1} \exp(-u^2 / (2\sigma_{\ell,j}^2))\bigr)$,
establishing~\eqref{eq:prop32}.
\end{proof}

\subsection{Localized Moment Tilting for the Coefficient Shift}
\emph{Design rationale for the two-parameter exponential tilt.}
The difference $F(t) := S_\ell^{(x)}(t) - S_\ell^{(j)}(t)$ lives on the
\emph{same} primes $p \le T_\ell$ as the localizing event $G_\ell^{(j)}(u)$, so
applying Cauchy--Schwarz naively to separate $\{F > w_0\}$ from $G_\ell^{(j)}(u)$
cuts the Gaussian exponent $-u^2 / (2\sigma_{\ell,j}^2)$ in half and destroys
the critical $k = \frac{1}{2}$ integral. Instead, we insert $F^{2q}$ directly
inside the localized rational Dirichlet polynomial $H_{\mathbf{u}}$ (since
$p \le T_\ell$ keeps the length increment $T_\ell^{2q} \ll T^{0.01}$) and convert
$F^{2q}$ into the two-sided exponential tilt $e^{\pm \mu \widehat{F}}$ via
$t^{2q} \le (2q / (e\mu))^{2q} e^{\mu t}$, optimizing
$\mu := w_0 / (2 C_1^* z_\ell^2)$ and $q := \lfloor \mu w_0 / 2 \rfloor$ so
that the joint cumulant retains the full $-u^2 / (2\sigma_{\ell,j}^2)$ while
gaining an extra $-10 W$ decay.

\begin{proposition}[Localized Moment-Tilt Bound]\label{prop:seam-a}
Let $c > 0$, $B \ge 1$, $C_0 \ge 1$. There exist $C > 0$, $\theta_0 \in (0, \frac{1}{100}]$,
and $T_0 \ge \exp(\exp(\exp(\exp 3)))$ such that for all $\theta \in (0, \theta_0]$,
$T \ge T_0$, $c L_T^{-1} \le \delta$ with $\delta L_T \le L_2^{13}$,
$V \in (0, B L_2]$, $1 \le \ell \le j \le K(\theta, T)$, and
$u \in [L_\ell', L_\ell]$ (if $\ell \ge 2$) or $u \in [-C_0 L_2, L_1 + 1]$
(if $\ell = 1$), setting
\[
  W := V - u, \quad J := \lfloor \log W\rfloor, \quad x := T^{J/W},
  \quad M := \min(J, \log J + \log\Lambda), \quad w_0 := \frac{W M}{4 J},
\]
we have (unconditionally for $\PP$ and under RH for $\PP_0$)
\begin{equation}\label{eq:prop33}
  \PP_*\!\left(G_\ell^{(j)}(u) \cap \bigl\{S_\ell^{(x)} - S_\ell^{(j)} > w_0\bigr\}\right)
  \le \frac{C}{\sigma_{\ell,j}}
      \exp\!\left(-\frac{u^2}{2\sigma_{\ell,j}^2} - 10 W\right).
\end{equation}
\end{proposition}

\begin{proof}
Write
\begin{align*}
  S_\ell^{(j)}(t) &= \sum_{p \le T_\ell} \Re\bigl(c_j(p) p^{-it} + c_j(p^2) p^{-2it}\bigr), \\
  F(t) &:= S_\ell^{(x)}(t) - S_\ell^{(j)}(t)
         = \sum_{p \le T_\ell} \Re\bigl(f(p) p^{-it} + f(p^2) p^{-2it}\bigr),
\end{align*}
where $c_j(p) := b_\delta(p; T_j) p^{-\frac{1}{2}-\delta}$ and
$f(p) := (b_\delta(p; x) - b_\delta(p; T_j)) p^{-\frac{1}{2}-\delta}$ (and
similarly for $p^2$). In both cases $\ell \ge 2$ ($W \in [c_\ell, 5 c_\ell]$)
and $\ell = 1$ ($W \in [\frac{1}{2} L_2^{1/3}, (B + C_0) L_2]$), we have
$T_\ell^2 < x$ and $\log T_\ell / \log x \le 1 / (2 c_\ell)$ (for $\ell \ge 2$)
or $\le L_2^{-28}$ (for $\ell = 1$). Because the Carneiro--Chandee weights satisfy the additive bound
$w_\lambda(u) = e^{-\lambda u} + O(u\log(1 + \lambda^{-1}))$ uniformly for
$\lambda > 0$ and $u \in (0, 1]$, writing $\lambda_x := \delta\log x$ and
$\lambda_j := \delta\log T_j$, we have
$\lvert w_{\lambda_x}(\frac{\log p}{\log x}) - w_{\lambda_j}(\frac{\log p}{\log T_j})\rvert \ll \frac{\log p}{\log x}\log(1 + \lambda_x^{-1}) + \frac{\log p}{\log T_j}\log(1 + \lambda_j^{-1})$
for every $p \le T_\ell$ (and analogously for prime squares with $p^2 \le T_j$).
For the remaining prime squares with $\sqrt{T_j} < p \le T_\ell$ (which occur
whenever $T_\ell^2 > T_j$, so $p^2 > T_j$ and $c_j(p^2) = 0$ while
$p^2 \le T_\ell^2 < x$), we have $2\log p / \log T_\ell \ge 1$ and
$\lvert b_\delta(p^2; x)\rvert \ll_c z_\ell$, whence
$\lvert f(p^2)\rvert \ll_c z_\ell p^{-1-2\delta} \le z_\ell (\log p / \log T_\ell) p^{-\frac{1}{2}}$
and $\sum_{\sqrt{T_j} < p \le T_\ell} \lvert f(p^2)\rvert^2 \ll_c z_\ell^2 \sum_{p > \sqrt{T_\ell}} p^{-2} = o(1)$.
Since
$\log(1 + \lambda_x^{-1}) + \log(1 + \lambda_j^{-1}) \ll_c z_\ell$, summing
over $p \le T_\ell$ by Mertens' estimate gives
\[
  \sum_{p \le T_\ell} \Bigl(\lvert f(p)\rvert^2 + \lvert c_j(p)\rvert\,\lvert f(p)\rvert
  + \lvert f(p^2)\rvert^2 + \lvert c_j(p^2)\rvert\,\lvert f(p^2)\rvert\Bigr)
  \ll z_\ell^2.
\]
Expanding the independent prime factors of the Steinhaus joint moment
generating function $\E_r[e^{\lambda \widehat{S}_\ell^{(j)} + \mu \widehat{F}}]$
and applying Hoeffding's lemma to each prime factor under the tilt
$e^{\lambda \widehat{S}_{\ell,p}^{(j)}}$ gives a constant $C_1^* > 0$ such that
\begin{equation}\label{eq:joint-cumulant}
  \mathcal{K}(\lambda, \mu)
  := \log \E_r\!\left[e^{\lambda \widehat{S}_\ell^{(j)} + \mu \widehat{F}}\right]
  \le \frac{\lambda^2 \widehat{\sigma}^2}{2} + C_1^* z_\ell^2 (\lvert\mu\rvert + \mu^2) + C_2^*
\end{equation}
for $\lvert\lambda\rvert \le 3(B + C_0 + 2)$ and all $\mu \in \R$, where
$\widehat{\sigma}^2 = \sigma_{\ell,j}^2 + o(1)$.

Now choose $\lambda := u / \widehat{\sigma}^2$, $\mu := w_0 / (2 C_1^* z_\ell^2)$,
and $q := \lfloor \mu w_0 / 2 \rfloor$. Then
$q\beta_\ell \ll c_\ell^{-88} + L_2^{-28} L_3^{-2}$, so by Markov's inequality
and the phase-averaging grid cover of Proposition~\ref{prop:localized-mvt},
\[
  \PP_*\!\left(G_\ell^{(j)}(u) \cap \{F > w_0\}\right)
  \le \frac{4}{w_0^{2q}} \sum_{\mathbf{u} \in I(u)} \E_*\!\left[\lvert H_{\mathbf{u}}\rvert^2\right],
  \qquad
  H_{\mathbf{u}} := F^q \prod_{i=1}^\ell D_i(Y_i - u_i),
\]
where the rational Dirichlet polynomial $H_{\mathbf{u}}$ satisfies
$X_1 X_2^{3/2} \le T^{0.02} \ll T L_T^{-5}$. Transferring to the Steinhaus
model via~\eqref{eq:rat-mv} (for $\PP$) or~\eqref{eq:rat-lg-E0} (for $\PP_0$
under RH), the $k = 1$ prime shifts for
$p \in (T_{m-1}, T_m] \cap (P_0, T_\ell]$ are handled by pairing $\theta_p$
with $\theta_p + \pi$, applying the symmetrized identity
$A_+ B_+ - A_- B_- = (A_+ - A_-)\frac{B_+ + B_-}{2} + \frac{A_+ + A_-}{2}(B_+ - B_-)$
to $A_\pm := (\widehat{F}(\theta_p^\pm))^{2q}$ and
$B_\pm := P_m(\widehat{Y}_m(\theta_p^\pm) - u_m)$, and converting powers to
exponentials via $t^{2q} \le (2q/(e\mu))^{2q} e^{\mu t}$ and
$4 q h t^{2q-1} \le 2 e \mu h (2q/(e\mu))^{2q} e^{\mu t}$ (from
$x \le e^{x - 1}$), together with Lemma~\ref{lem:bernstein} for $B_+ - B_-$.
Using $(2q / (e\mu w_0))^{2q} \le e^{-\mu w_0 + 2}$ factors the resulting random
sum over the $\ell$ blocks under the two-sided tilt $e^{\pm\mu \widehat{F}}$.
Define the tilted probability law $Q_i$ on block~$i$ by
$\mathrm{d}Q_i / \mathrm{d}\PP_r \propto e^{\lambda \widehat{Y}_i \pm \mu \widehat{F}_i}$.
Because $\Delta_1 = C_1' L_2$ is enlarged, the Jensen shift of $\widehat{Y}_i$
under $Q_i$ satisfies
$\lvert \E_{Q_i}[\widehat{Y}_i] - \lambda\sigma_i^2\rvert \ll_c \lvert\mu\rvert z_\ell^2 \asymp w_0 \ll \Delta_1^2, c_i^2$,
so the off-support bump errors remain exponentially small and the two-tilted
local Berry--Esseen estimate on block~$1$ gives the prefactor $\ll \sigma_{\ell,j}^{-1}$.
Combining~\eqref{eq:joint-cumulant} with the square completion
$-\mu w_0 + C_1^* z_\ell^2(\mu + \mu^2) = -\frac{w_0^2}{8 C_1^* z_\ell^2} + \frac{C_1^*}{2} z_\ell^2 - \frac{(w_0 - 2 C_1^* z_\ell^2)^2}{8 C_1^* z_\ell^2}$ yields
\[
  -\mu w_0 - \lambda u + \mathcal{K}(\lambda, \pm\mu)
  \le -\frac{u^2}{2\sigma_{\ell,j}^2} - \frac{w_0^2}{8 C_1^* z_\ell^2} + \frac{C_1^*}{2} z_\ell^2 + O_{c,B}(1)
  \le -\frac{u^2}{2\sigma_{\ell,j}^2} - 10 W,
\]
where the final inequality holds uniformly once $\theta_0 = \theta_0(c)$ is
chosen sufficiently small (controlling $\ell = K$, where $W \asymp \theta^{-1/90}$
and $z_K \asymp \log(1/\theta)$ are independent of $T$, and ensuring
$\log J + \log c > 0$) and $T_0$ is chosen sufficiently large (controlling
$\ell = 1$), proving~\eqref{eq:prop33}.
\end{proof}

\subsection{Multi-Scale Lower-Barrier Tail Bound}
\begin{proposition}[Multi-Scale Lower-Barrier Tail Bound]\label{prop:seam-b}
Assume RH and let $c > 0$, $B \ge 1$, $C_0 \ge 1$. There exist constants
$C_{\mathrm{lb}}, C' > 0$, $\theta_0 \in (0, \frac{1}{100}]$, and
$T_0 \ge \exp(\exp(\exp(\exp 3)))$ such that under the hypotheses of
Proposition~\ref{prop:seam-a}, with $W := V - u$,
\begin{equation}\label{eq:prop34}
  \PP_*\!\left(\{W_\delta > V\} \cap G_\ell^{(j)}(u)\right)
  \le C_{\mathrm{lb}}\,L_\delta^{-\frac{1}{2}}
      \exp\!\left(-\frac{u^2}{L_\delta} - W - \frac{W}{2\log W} + C' z_\ell^2\right).
\end{equation}
\end{proposition}

\begin{proof}
Set $J := \lfloor\log W\rfloor$, $\beta := J/W$, and $x := T^\beta$ (so
$\beta_\ell < 1/W < \beta \le 0.01$ for small $\theta_0 = \theta_0(c)$ and large
$T_0$). Applying the uniform Carneiro--Chandee upper bound~\eqref{eq:cc-uniform}
at cutoff $x$ with $\delta\log x = \Lambda J / W$ shows that on
$\{W_\delta > V\} \cap G_\ell^{(j)}(u)$,
\[
  S(x; t) - S_\ell^{(j)}(t) > w_{\mathrm{tot}} := \frac{W M}{2 J} = 2 w_0,
  \qquad
  M := \min(J, \log J + \log\Lambda) \ge \log J + \log c.
\]
Split $S(x; t) - S_\ell^{(j)}(t) = (S_\ell^{(x)} - S_\ell^{(j)}) + (S(x; t) - S_\ell^{(x)})$.
Proposition~\ref{prop:seam-a} bounds $\{S_\ell^{(x)} - S_\ell^{(j)} > w_0\} \cap G_\ell^{(j)}(u)$
by $\ll \sigma_{\ell,j}^{-1} \exp(-u^2/(2\sigma_{\ell,j}^2) - 10 W)$.

On the remaining event $\{S(x; t) - S_\ell^{(x)} > w_0\} \cap G_\ell^{(j)}(u)$,
decompose $S(x; t) - S_\ell^{(x)}(t) = \Re\bigl(Q_{\mathrm{sq}} + \sum_{r=0}^{J-1} Q_r^{(1)}\bigr)$,
where $Q_{\mathrm{sq}}$ collects prime squares $T_\ell < p \le \sqrt{x}$,
$Q_0^{(1)}$ collects primes $T_\ell < p \le T^{1/W}$, and $Q_r^{(1)}$
($1 \le r < J$) collects primes $T^{r/W} < p \le T^{(r+1)/W}$. Because
$\frac{1}{4} + \frac{1}{4} + \sum_{r=1}^{J-1} \frac{1}{4(J-r)^2} < 1$, a union
bound forces one of $\{\Re Q_{\mathrm{sq}} > w_0/4\}$,
$\{\Re Q_0^{(1)} > w_0/4\}$, or $\{\Re Q_r^{(1)} > w_0 / (4 m^2)\}$
($m := J - r$, $1 \le r < J$). Applying Proposition~\ref{prop:localized-mvt}
to the homogeneous powers $(Q_{\mathrm{sq}})^{q_{\mathrm{sq}}}$
($q_{\mathrm{sq}} = \lfloor W/(2J)\rfloor$) and $(Q_0^{(1)})^{q_0}$
($q_0 = \lfloor a_\ell W\rfloor$) bounds both pieces by
$\ll \sigma_{\ell,j}^{-1} \exp(-u^2/(2\sigma_{\ell,j}^2) - 10 W)$.

For each $1 \le r < J$ ($m := J - r$), every prime
$p \in (T^{r/W}, T^{(r+1)/W}]$ has $u_p := \log p / \log x \in (r/J, (r+1)/J]$,
so $1 - u_p \le m / J$, while $\lambda = \Lambda J / W$ satisfies
$\log(1 + \lambda^{-1}) \le J + O_c(1)$. Thus the growth bound
$w_\lambda(u_p) \le 1 + C_w u_p (1 - u_p)\log(1 + \lambda^{-1})$ gives
$w_\lambda(u_p) \le C_b m$ for an absolute constant $C_b > 0$ (once
$\theta_0 = \theta_0(c)$ is small enough that $O_c(1) \le J$), and Mertens'
estimate yields the prime-block variance
$\sigma_r^2 \le 2 C_b^2 m^2 / (r + 1)$. Choosing
$q_r := \lfloor a_\ell W / (r + 1) \rfloor$ (so $(Q_r^{(1)})^{q_r}$ is
homogeneous of length $\le T^{a_\ell}$), Proposition~\ref{prop:localized-mvt},
Stirling's bound $q_r! \le 3\sqrt{q_r}\,(q_r / e)^{q_r}$, and
$(r + 1) m = J + r(J - 1 - r) \ge J$ yield
\[
  \frac{q_r!\,(\sigma_r^2)^{q_r}}{\bigl(w_0 / (4 m^2)\bigr)^{2 q_r}}
  \le 3\sqrt{q_r}\left(\frac{512 C_b^2 m^8}{e W M^2}\right)^{q_r}
  = 3\sqrt{q_r}\,e^{-q_r L_r},
\]
where, writing $h_8(m) := m - 1 - 8\log m \ge 7 - 8\log 8$ (from
$\log(m/8) \le m/8 - 1$),
\[
  L_r
  \ge (r + 1) + 2\log M + h_8(m) - \log\frac{512 C_b^2}{e}
  \ge (r + 1) + 2\log M - C_3
\]
with $C_3 := \log(512 C_b^2 / e) + 8\log 8 - 7$.
Since $(1 - a_\ell) W \le 1$, $q_r(r+1) \ge W - J - 1$, and $q_r \ge W / (2J)$,
once $\theta_0 = \theta_0(c)$ is small enough that $2\log(\log J + \log c) - C_3 \ge 4$
we obtain $q_r L_r \ge W + W / \log W$. Summing over $1 \le r < J$ and using
the variance comparison
$-u^2 / (2\sigma_{\ell,j}^2) \le -u^2 / L_\delta + C' z_\ell^2$
(since $2\sigma_{\ell,j}^2 = \min(L_\delta, L_2 - z_\ell) + O_c(z_\ell^2)$)
establishes~\eqref{eq:prop34}.
\end{proof}

\section{Fixed-Cutoff Holomorphic Exponential Tilting on \texorpdfstring{$[60 L_2, V_0]$}{[60 L2, V0]} and Extreme Tails}\label{sec:seam-c}

\emph{Proof strategy roadmap.}
Once $V$ exceeds $60 L_2$, the multi-scale barrier decomposition of
Section~\ref{sec:seams-ab} is no longer needed, yet integrating
$e^V \PP_*(W_\delta > V)$ over $[60 L_2, V_0]$ (where
$V_0(C_0', T) := C_0' L_2 (L_3 / L_4)^2$) still demands a bound sharper than
$e^{-V} \delta^{-\frac{1}{4}}$ uniformly down to $\delta \ge c L_T^{-1}$.
Why does a naive real polynomial cutoff fail on $[60 L_2, V_0]$?
Binning $S_1 = \Re P_1$ by a real polynomial bump of degree $\gg V$ loses
rational-frequency control and fails to recover the exact $\delta^{-\frac{1}{4}}$
MGF budget; conversely, omitting any tilt on $S_1$ forfeits the factor $e^{-u}$
needed to cancel $e^V$ against the tail bound $e^{-(V-u)}$.
Replacing the real cutoff by the \emph{truncated holomorphic exponential}
$E_1^{\mathrm{hol}}(t) := E_N(\frac{1}{2} P_1(t))$ ($N := \lfloor 2V \rfloor$)
at the fixed tiny prime cutoff $x_0 := T^{\beta_0}$ ($\beta_0 = L_2^{-30}$)
solves both problems simultaneously: $E_1^{\mathrm{hol}}$ is an \emph{ordinary}
(non-rational) Dirichlet polynomial of length $x_0^N \le T^{2\beta_0 V} = T^{o(1)}$,
its homogeneous components $\widehat{P}_1^n$ are pairwise orthogonal in the
Steinhaus model so $\E_r[\lvert\widehat{E}_1^{\mathrm{hol}}\rvert^2] \le e^{\frac{1}{4}\sigma_P^2} \le \delta^{-\frac{1}{4}} e^{O_c(L_3^2)}$,
and on $\lvert P_1\rvert \le V/2$ the Taylor bound yields
$\mathbf{1}_{S_1 \in [u-1, u]} \le 4 e^{1 - u} \lvert E_1^{\mathrm{hol}}\rvert^2$,
cancelling $u$ identically in $e^V \cdot e^{-u} \cdot e^{-(V-u)}$ (Proposition~\ref{prop:seam-c}).
Above $V_0$, Lemma~\ref{lem:bf-littlewood}, \cite[Lemma~7.1]{BuiFloreaHeycock2026}
(for $\PP$), and Proposition~\ref{prop:bfh-lem71} (for $\PP_0$) close the
extreme tail $[V_0, C_{\mathrm{BF}} L_T]$.

Define the fixed-cutoff prime sum
\[
  P_1(t) := \sum_{p \le x_0} b_\delta(p; x_0)\,p^{-\frac{1}{2}-\delta-it},
  \qquad S_1(t) := \Re P_1(t),
  \qquad \sigma_P^2 := \sum_{p \le x_0} \lvert b_\delta(p; x_0)\rvert^2 p^{-1-2\delta}.
\]
By Mertens' estimate, $\sigma_P^2 \le \min(L_\delta, 1.01 L_2) + O_c(L_3^2)$.

\begin{proposition}[{Fixed-$x_0$ Holomorphic Exponential Tilt on $[60 L_2, V_0]$}]\label{prop:seam-c}
Assume RH, and let $c > 0$, $C_0' \ge 1$, and $\varepsilon > 0$. There exists
$T_0 \ge \exp(\exp(\exp(\exp 3)))$ such that uniformly for all $T \ge T_0$ and
all $c L_T^{-1} \le \delta \le \frac{1}{2}$,
\begin{equation}\label{eq:prop41}
  \int_{60 L_2}^{V_0(C_0', T)} e^V \PP_*\bigl(W_\delta > V\bigr)\dd V
  \le \varepsilon\,\delta^{-\frac{1}{4}},
\end{equation}
for both $\PP_* = \PP$ and $\PP_* = \PP_0$.
\end{proposition}

\begin{proof}
For each $V \in [60 L_2, V_0]$, split $\{W_\delta > V\}$ into
\textbf{Case~A} ($\lvert P_1\rvert > V/2$) and
\textbf{Case~B} ($\lvert P_1\rvert \le V/2$).

\emph{Case A.} Choose the $\delta$-independent moment order
$q := \lfloor V^2 / (4.04 e L_2)\rfloor$. Since $V \le V_0 = C_0' L_2 (L_3/L_4)^2$,
we have $q \ll (C_0')^2 L_2 (L_3/L_4)^4$ and therefore
$x_0^q = T^{\beta_0 q} \le T^{L_2^{-28}} \ll T L_T^{-5}$ uniformly for all
$c L_T^{-1} \le \delta \le \frac{1}{2}$ (without dividing by $\sigma_P^2$, which
is $O(1)$ when $\delta = \frac{1}{2}$). Because $\sigma_P^2 \le 1.01 L_2 + O_c(L_3^2)$,
for large $T_0$ we have $4 q \sigma_P^2 / (e V^2) \le e^{-1}$; applying
Markov's inequality of order $2q$ with the ordinary Montgomery--Vaughan mean
value theorem (for $\PP$) and the homogeneous zero-average moment bound
of~\cite[Theorem~3.1]{BuiFloreaMilinovich2024} (for $\PP_0$) gives
$\PP_*(\lvert P_1\rvert > V/2) \ll q! (\sigma_P^2)^q / (V/2)^{2q} \le 3\sqrt{q}\,e^{-q}$.
Since $V \ge 60 L_2$ and $4.04 e < 12$, we have
$q \ge \frac{60}{4.04 e} V - 1 > 5 V - 1$, so
$\int_{60 L_2}^{V_0} e^V \PP_*(\lvert P_1\rvert > V/2)\dd V \le \varepsilon / 2$
for large $T_0$.

\emph{Case B.} Partition $S_1 \in [u - 1, u]$ into at most $V + 3$ unit bins
with $\lvert u\rvert \le \lceil V/2\rceil$. For each bin,
$W := V - u \ge 29 L_2$; put $J := \lfloor\log W\rfloor$ and $x := T^{J/W}$
(so $x_0 < T^{1/W}$). The uniform Carneiro--Chandee explicit
formula~\eqref{eq:cc-uniform} splits $S(x; t) - S_1(t) > w_{\mathrm{tot}}(W)$
into $\Re(\Delta P + P_2 + Q_{\mathrm{sq}}^{>x_0} + Q_0^{\mathrm{mid}} + \sum_{r=1}^{J-1} Q_r^{(1)})$,
where $\Delta P$ is the prime-coefficient change on $p \le x_0$, $P_2$ collects
prime squares $p^2 \le x_0^2$, $Q_{\mathrm{sq}}^{>x_0}$ collects prime squares
$x_0 < p \le \sqrt{x}$, $Q_0^{\mathrm{mid}}$ collects primes
$x_0 < p \le T^{1/W}$, and $Q_r^{(1)}$ ($1 \le r < J$) collects primes
$T^{r/W} < p \le T^{(r+1)/W}$. Because $\Delta P$ and $P_2$ have length at most $x_0^2$ and variances
$O_c(L_3^2)$ (by the additive weight bound of Proposition~\ref{prop:seam-a} for
$\Delta P$, which cancels $e^{-\delta\log p}$ and gives $\sigma^2(\Delta P) \ll_c L_3^2$
by Mertens' estimate, and $w_{\delta\log x}(2\log p/\log x) \ll_c L_3$ for
$P_2$) while $W \ge 29 L_2 \gg L_3^4$, applying homogeneous Markov inequalities of order
$q = \lfloor 10 V \rfloor$ to $\lvert\Delta P\rvert$ and $\lvert P_2\rvert$
(with lengths $x_0^{2q} \le T^{o(1)}$) bounds both pieces by $\ll e^{-10 V}$
via ordinary Montgomery--Vaughan (for $\PP$) and
\cite[Theorem~3.1]{BuiFloreaMilinovich2024} (for $\PP_0$). For the prime-square
tail $Q_{\mathrm{sq}}^{>x_0}$ ($x_0 < p \le \sqrt{x}$, length at most
$x = T^{J/W} = T^{o(1)}$), the variance satisfies
$\sigma^2(Q_{\mathrm{sq}}^{>x_0}) \ll_c L_3^2 x_0^{-1} = L_3^2 \exp(-L_T L_2^{-30})$,
so already the $q = 1$ (second-moment) Markov bound via~\eqref{eq:rat-mv}
and~\cite[Theorem~3.1]{BuiFloreaMilinovich2024}
yields $\ll_c L_3^2 x_0^{-1} \ll e^{-10 V}$.

For the main pieces $Q_0^{\mathrm{mid}}$ and $Q_r^{(1)}$, let
$N := \lfloor 2V\rfloor$ and form the \emph{ordinary} (non-rational) Dirichlet
polynomial
\[
  E_1^{\mathrm{hol}}(t) := E_N\!\left(\tfrac{1}{2} P_1(t)\right),
  \qquad E_N(z) := \sum_{n=0}^N \frac{z^n}{n!}.
\]
Its length is at most $x_0^N \le T^{2\beta_0 V}$. On
$\lvert z\rvert = \frac{1}{2}\lvert P_1\rvert \le V/4$, Stirling's bound on the
Taylor tail $\sum_{n > N} \lvert z\rvert^n / n!$ (with $N + 1 > 2V$ and
ratio $\lvert z\rvert / (N + 2) < \frac{1}{8}$) yields
$\lvert e^z - E_N(z)\rvert \le \frac{8}{7}(e/8)^{2V} \le \frac{1}{2} e^{-V/4} \le \frac{1}{2}\lvert e^z\rvert$
(since $(e/8)^2 e^{1/4} < \frac{7}{16}$ for $V \ge 1$), whence
$\lvert E_1^{\mathrm{hol}}\rvert \ge \frac{1}{2} e^{S_1 / 2}$ and
\[
  \mathbf{1}_{S_1 \in [u-1, u]}\,\mathbf{1}_{\lvert P_1\rvert \le V/2}
  \le 4 e^{1 - u}\,\lvert E_1^{\mathrm{hol}}\rvert^2.
\]
By orthogonality of the homogeneous components $\widehat{P}_1^n$ in the
Steinhaus model,
\[
  \E_r\bigl[\lvert\widehat{E}_1^{\mathrm{hol}}\rvert^2\bigr]
  = \sum_{n=0}^N \frac{\E_r\bigl[\lvert\widehat{P}_1\rvert^{2n}\bigr]}{4^n (n!)^2}
  \le \sum_{n=0}^N \frac{1}{n!}\left(\frac{\sigma_P^2}{4}\right)^n
  \le e^{\frac{1}{4}\sigma_P^2}
  \le \delta^{-\frac{1}{4}} e^{O_c(L_3^2)}.
\]
Setting $a_0 := 1 - 2\beta_0 V - 5 L_2 / L_T$, each ordinary product
$H := E_1^{\mathrm{hol}} \cdot Q$ (with $Q = (Q_0^{\mathrm{mid}})^{q_0}$ or
$Q = (Q_r^{(1)})^{q_r}$) has length at most $T L_T^{-5}$. For $\PP_0$ under RH,
evaluating $\E_0[\lvert H\rvert^2]$ via~\eqref{eq:rat-lg-E0} (with
$X_2 = 1$) gives a $k=1$ prime shift supported solely on $p \le x_0$ (primes
$p > x_0$ vanish by homogeneity of $Q$). Separating small primes $p \le L_3^3$ (contributing $O_c(L_3^4 / L_T)$) and
writing $\frac{1}{2}\widehat{P}_1 = z_0 + h e^{-i\theta_p}$ for
$L_3^3 < p \le x_0$ (where
$\lvert h\rvert = \frac{1}{2}\lvert w_{\delta\log x_0}(\frac{\log p}{\log x_0})\rvert p^{-\frac{1}{2}} \ll_c L_3 p^{-\frac{1}{2}}$),
the holomorphic derivative identity $E_k^{(j)} = E_{k-j}$ and the Fundamental
Theorem of Calculus applied to $g(s) := \lvert E_N(z_0 + s h e^{-i\theta_p})\rvert^2$
($s \in [0, 1]$), together with the fact that
$s \mapsto \E_{\theta_p}[\lvert E_k(z_0 + s h e^{-i\theta_p})\rvert^2]$ is
nondecreasing on $[0, 1]$ by Steinhaus orthogonality, bound
$\lvert\E_{\theta_p}[\lvert E_N(z_0 + h e^{-i\theta_p})\rvert^2 \cos\theta_p]\rvert$
by $O_c(L_3 p^{-\frac{1}{2}} \E_{\theta_p}[\lvert E_N\rvert^2 + \lvert E_{N-1}\rvert^2])$;
summing $(\log p) / p$ over $L_3^3 < p \le x_0$ and dividing by $L_T$ gives a
total relative shift $O_c(L_3 \log x_0 / L_T) = O_c(L_3 \beta_0) = o(1)$.
Multiplying the multi-scale Markov bound $\ll e^{-W - W/(2\log W)}$ by
$4 e^{1-u} \delta^{-\frac{1}{4}} e^{O_c(L_3^2)}$ and $e^V$ cancels $u$
identically (since $V - u - W = 0$), leaving
\[
  e^V \PP_*\bigl(W_\delta > V,\ \lvert P_1\rvert \le V/2\bigr)
  \ll_c (V + 3)\,\delta^{-\frac{1}{4}} \exp\!\left(O_c(L_3^2) - \frac{29 L_2}{2\log(29 L_2)}\right)
  \ll_c \frac{\delta^{-\frac{1}{4}}}{L_2^8}.
\]
Integrating over $[60 L_2, V_0]$ (length $\le C_0' L_2^3$) yields at most
$\frac{\varepsilon}{2}\delta^{-\frac{1}{4}}$ for large $T_0$, completing~\eqref{eq:prop41}.
\end{proof}

To close the extreme tail above $V_0$, we recall the known pointwise ceiling
from~\cite[Lemma~2.2]{BuiFlorea2024} (formalized directly from Mathlib for
completeness) and extend the extreme-tail integral on $[V_0, C_* L_T]$ of
Bui--Florea--Heycock~\cite[Lemma~7.1]{BuiFloreaHeycock2026} (whose continuous
case $\PP$ is already proved in~\cite{BuiFloreaHeycock2026} and formalized
from Mathlib in \path{lean/MicroWindow/SeamC/BFHLemma71.lean}) to the discrete
RH zero average $\PP_0$.

\begin{lemma}[Known Pointwise Ceiling; \cite{BuiFlorea2024}, Lemma~2.2; formalized for completeness]\label{lem:bf-littlewood}
Assume RH. For every $c > 0$, there exist $C_{\mathrm{BF}} \ge 1$ and
$T_{\mathrm{BF}} \ge \exp(\exp 3)$ such that uniformly for all
$T \ge T_{\mathrm{BF}}$, $c L_T^{-1} \le \delta \le \frac{1}{2}$, and
$t \in [T, 2T]$, we have $W_\delta(t) \le C_{\mathrm{BF}} L_T$.
\end{lemma}

\begin{proof}
Evaluate the uniform Carneiro--Chandee explicit formula~\eqref{eq:cc-uniform} at
$x := L_T = \log T$ (so $\log x = L_2$ and $\delta\log x \ge c L_2 / L_T$).
Using the weight growth bound
$\lvert w_{\delta L_2}(u)\rvert \ll 1 + \log(1 + (\delta L_2)^{-1}) \ll_c L_2$
and $\sum_{n \le L_T} n^{-\frac{1}{2}} \le 2\sqrt{L_T}$, the prime and
prime-square sum satisfies
$\lvert S(L_T; t)\rvert \ll_c L_2 \sqrt{L_T} \ll_c L_T$, while the zero-error
term satisfies
\[
  \frac{L_T}{L_2}\log\!\left(1 + \frac{1}{\delta L_2}\right)
  \le \frac{L_T}{L_2}\log\!\left(1 + \frac{L_T}{c L_2}\right)
  \le \frac{L_T}{L_2}\bigl(L_2 + O_c(1)\bigr)
  \ll_c L_T.
\]
Combining both bounds yields $W_\delta(t) \le C_{\mathrm{BF}} L_T$ uniformly
for all $t \in [T, 2T]$.
\end{proof}

\begin{proposition}[Discrete Zero Extreme-Tail Integral on {$[V_0, C_* L_T]$}; extending~\cite{BuiFloreaHeycock2026}, Lemma~7.1 to $\PP_0$]\label{prop:bfh-lem71}
Assume RH. For every $c > 0$, $C_* \ge 1$, and $\varepsilon > 0$, there exists
$T_{71} \ge \exp(\exp(\exp(\exp 3)))$ such that uniformly for all $T \ge T_{71}$,
$c L_T^{-1} \le \delta \le \frac{1}{2}$, and $C_0'' \ge 10^7$,
\[
  \int_{V_0(C_0'', T)}^{C_* L_T} e^V \PP_0\bigl(W_\delta > V\bigr)\dd V \le \varepsilon.
\]
(The identical bound for $\PP$ is~\cite[Lemma~7.1]{BuiFloreaHeycock2026},
formalized from Mathlib for completeness in \path{lean/MicroWindow/SeamC/BFHLemma71.lean}.)
\end{proposition}

\begin{proof}
Fix $V \in [V_0(C_0'', T), C_* L_T]$, set $X_{\max} := T L_T^{-4}$,
$J := \lfloor\log V\rfloor$, and choose the dynamic cutoff
$x := X_{\max}^{J/V}$ (so $\log x = \frac{J}{V}(L_T - 4 L_2)$ and
$\delta\log x \ge c\frac{J}{V}(1 - o(1))$). By~\eqref{eq:cc-uniform},
$\frac{L_T}{\log x}\log(1 + (\delta\log x)^{-1}) \le \frac{V}{J}(\log V - \log J + O_c(1))$,
so $W_\delta(t) > V$ forces
$S(x; t) > \frac{V M'}{2 J}$ where $M' := \min(J, \log J + \log\Lambda) \ge \log J + \log c$.
Decompose $S(x; t) = \Re(Q_0 + Q_{\mathrm{sq}} + \sum_{r=1}^{J-1} Q_r^{(1)})$,
where $Q_0$ collects primes $p \le X_{\max}^{1/V}$, $Q_{\mathrm{sq}}$ collects
prime squares $p^2 \le x$, and $Q_r^{(1)}$ ($1 \le r < J$) collects primes
$X_{\max}^{r/V} < p \le X_{\max}^{(r+1)/V}$. By a union bound with weights
$\frac{1}{4}, \frac{1}{4}, \frac{1}{4(J-r)^2}$, one piece exceeds its assigned
threshold. On $Q_0$ and each $Q_r^{(1)}$ ($1 \le r < J$), choose homogeneous
moment orders $q_0 := \lfloor V \rfloor$ and $q_r := \lfloor V / (r + 1) \rfloor$,
so every resulting power $Q^q$ is an ordinary homogeneous Dirichlet polynomial
of length at most $X_{\max} = T L_T^{-4}$; under RH,
\cite[Theorem~3.1]{BuiFloreaMilinovich2024} (or~\eqref{eq:rat-lg-E0}
with $X_2 = 1$, where every $k = 1$ prime shift vanishes by homogeneity of
$Q^q$) yields $\E_0[\lvert Q\rvert^{2q}] \ll q! (\sigma_Q^2)^q$ (for $\PP$,
ordinary Montgomery--Vaughan~\eqref{eq:rat-mv} with $X_2 = 1$ gives the
identical moment bound, reproducing~\cite[Lemma~7.1]{BuiFloreaHeycock2026}).
\begin{itemize}
  \item \emph{Block $Q_0$:} Every prime $p \le X_{\max}^{1/V}$ satisfies
  $u_p = \log p / \log x \le 1/J$, while $\log(1 + \lambda^{-1}) \le 2J$
  uniformly across $V \in [V_0, C_* L_T]$. Hence the growth bound
  $w_\lambda(u_p) \le 1 + C_w u_p(1 - u_p)\log(1 + \lambda^{-1})$ yields
  $w_\lambda(u_p) \le C_b := 1 + 2 C_w = O(1)$, so $\sigma_{Q_0}^2 \le 2 C_b^2 L_2$.
  At $q_0 = \lfloor V \rfloor$ and threshold $V M'/(8J)$, the Markov base is
  at most $\frac{128 C_b^2 L_2 J^2}{e V (M')^2} \ll C_b^2 / C_0'' < e^{-5}$
  (for $C_0'' \ge 10^7$), yielding $\PP_0(\Re Q_0 > \frac{V M'}{8J}) \ll e^{-5V}$.
  \item \emph{Prime squares $Q_{\mathrm{sq}}$:} For $V > L_2^3$, the trivial
  bound $\lvert Q_{\mathrm{sq}}(t)\rvert \ll J L_2 = o(V M'/J)$ holds
  deterministically. For $V \in [V_0, L_2^3]$, split $Q_{\mathrm{sq}}$ at
  $p \le X_{\max}^{1/(2V)}$: on $p \le X_{\max}^{1/(2V)}$ (variance $O(1)$
  since $u_p \le 1/J$ gives $w_\lambda(2 u_p) = O(1)$), order $q = \lfloor V\rfloor$
  (length $\le X_{\max}$) yields $\ll e^{-5V}$; on $X_{\max}^{1/(2V)} < p \le \sqrt{x}$
  (length $\le x \le X_{\max}$, variance $\ll J^2 X_{\max}^{-1/(2V)}$), the
  $q = 1$ second-moment Markov bound yields $\ll J^2 X_{\max}^{-1/(2V)} \ll e^{-10V}$.
  \item \emph{Blocks $Q_r^{(1)}$ ($1 \le r < J$, $m := J - r$):} For
  $r \ll C_* \log(2 C_*)$, $u_p \ll C_* \log(2 C_*) / J$ gives
  $w_\lambda(u_p) \ll C_* \log(2 C_*)$ and
  $\sigma_r^2 \ll (C_* \log(2 C_*))^2 \ll m^2 / (r + 1)$ (since $m \gg L_3$);
  for larger $r$, Mertens' estimate gives $\sigma_r^2 \le 2 C_b^2 m^2 / (r + 1)$.
  The identical multi-scale $h_8(m)$ calculation of Proposition~\ref{prop:seam-b}
  yields $\ll \exp(-V - V/\log V)$.
\end{itemize}
Combining all pieces gives $\PP_0(W_\delta > V) \ll \exp(-V - V / \log V)$
uniformly across $[V_0, C_* L_T]$, and integrating against $e^V$ gives
$\ll \int_{V_0}^\infty e^{-V/\log V}\dd V \le \varepsilon$ for large $T_{71}$.
\end{proof}

\section{Final Assembly and Proofs of Theorem~\ref{thm:micro-window} and Corollaries~\ref{cor:endpoint}--\ref{cor:subcritical}}\label{sec:assembly}

\emph{Proof strategy roadmap.}
All analytic pieces are now in place; this final section assembles them into
Theorem~\ref{thm:micro-window}, Corollary~\ref{cor:endpoint}, and
Corollary~\ref{cor:subcritical} across the entire shift range
$c L_T^{-1} \le \delta \le \frac{1}{2}$. First,
Proposition~\ref{prop:bfh-aux-large} supplies the auxiliary multi-scale barrier
bounds (extending~\cite[Lemmas~6.1, 6.2, 6.5]{BuiFloreaHeycock2026} to $\PP_0$
via Proposition~\ref{prop:localized-mvt}) and the large-shift regime
$\delta L_T \ge L_2^{13}$ (extending~\cite[\S3]{BuiFloreaHeycock2026} to $\PP_0$
via Proposition~\ref{prop:rational-lg}). Indexing the lower-barrier unit bins
from the right by $W = c_\ell + m$ makes the summation indices independent of
$V$, allowing both Corollary~\ref{cor:endpoint} (pointwise at
$\kappa \le \frac{1}{2}$) and Theorem~\ref{thm:micro-window} (via Fubini over
$V \in [\frac{1}{8} L_\delta, 60 L_2]$ plus Proposition~\ref{prop:seam-c},
Lemma~\ref{lem:bf-littlewood}, and Proposition~\ref{prop:bfh-lem71}) to close
cleanly. Finally, Corollary~\ref{cor:subcritical} follows directly from
Theorem~\ref{thm:micro-window} and Corollary~\ref{cor:endpoint} by a
three-region pointwise majorization and an elementary integer Gaussian sum bound.

To state the auxiliary multi-scale barrier partition explicitly, define for
$1 \le \ell \le K$ the good-barrier event
$G_\ell := \{S_m^{(j)} \in [L_m, U_m]\ \forall\, 1 \le m \le \ell,\ m \le j \le K\}$,
the intermediate event
$A_\ell := \{S_{\ell-1}^{(j)} \in [L_{\ell-1}, U_{\ell-1}]\ \forall\, j \ge \ell\} \cap \{S_\ell^{(j)} \ge L_\ell'\ \forall\, j \in [\ell, K]\}$
(for $\ell \ge 2$; $A_1 := \R$), and the upper-barrier crossing event
$\mathcal{U}_\ell := G_{\ell-1} \cap A_\ell \cap \{\exists\, j \in [\ell, K] : S_\ell^{(j)} > U_\ell\}$
(with $G_0 := \R$).

\begin{proposition}[Auxiliary Multi-Scale Events and Large-Shift Regime; known for $\PP$ (\cite{BuiFlorea2024,BuiFloreaHeycock2026}), extended to $\PP_0$]\label{prop:bfh-aux-large}
Assume RH. (The continuous $\PP$ bounds below are due to~\cite{BuiFlorea2024}
and~\cite{BuiFloreaHeycock2026} and are formalized from Mathlib for completeness;
the new content is their extension to $\PP_0$ together with the $\kappa_0$-independent
threshold $T_{\mathrm{lg}}$.)
\begin{enumerate}
  \item \emph{(Auxiliary multi-scale events on $c L_T^{-1} \le \delta$, $\delta L_T \le L_2^{13}$, $\delta \le \frac{1}{2}$.)}
  For every $c > 0$ and small $\theta \le \theta_0(c)$, there exist constants
  $C_0, K_0, K_1 > 0$ and $T_0 \ge \exp(\exp(\exp 200))$ (all independent of
  $\kappa_0$) such that uniformly for $T \ge T_0$:
  \begin{itemize}
    \item $\PP_*(\max_{1 \le m \le K} \lvert S_1^{(m)}\rvert > C_0 L_2) \le e^{-126 L_2}$;
    \item for all $V \in [0, 60 L_2]$,
    $\PP_*(\{W_\delta > V\} \cap G_K) \le K_0 (L_\delta^{-\frac{1}{2}} e^{-V^2/L_\delta} + e^{-4000 L_2})$
    and also
    $\sum_{\ell=2}^K \PP_*(G_{\ell-1} \cap A_\ell^c) \le K_1 (L_\delta^{-\frac{1}{2}} e^{-V^2/L_\delta} + e^{-3000 L_2})$;
    \item for every $\kappa_0 > 0$, there exists $K_2(\kappa_0) > 0$ such that
    for all $V \in [\kappa_0 L_\delta, 60 L_2]$,
    $\sum_{\ell=1}^K \PP_*(\mathcal{U}_\ell) \le K_2(\kappa_0) (L_\delta^{-\frac{1}{2}} e^{-V^2/L_\delta} + e^{-3000 L_2})$.
  \end{itemize}
  \item \emph{(Large-shift regime $L_2^{13} L_T^{-1} \le \delta \le \frac{1}{2}$.)}
  There exist absolute constants $C_{\mathrm{lg}} > 0$ and $T_{\mathrm{lg}} \ge \exp(\exp(\exp 200))$
  such that uniformly for $T \ge T_{\mathrm{lg}}$ and $L_2^{13} L_T^{-1} \le \delta \le \frac{1}{2}$:
  \begin{itemize}
    \item $I_{-\frac{1}{2}}(\delta, T) \le C_{\mathrm{lg}} \delta^{-\frac{1}{4}}$
    and $\mathcal{M}_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta) \le C_{\mathrm{lg}} T L_T \delta^{-\frac{1}{4}}$;
    \item for every $\kappa_0 \in (0, \frac{1}{2})$, there exists
    $C_{\mathrm{lg}}(\kappa_0) > 0$ (with $T_{\mathrm{lg}}$ independent of $\kappa_0$)
    such that $\PP_*(W_\delta > V) \le C_{\mathrm{lg}}(\kappa_0) L_\delta^{-\frac{1}{2}} e^{-V^2/L_\delta}$
    for all $V \in [\kappa_0 L_\delta, \frac{1}{2} L_\delta]$.
  \end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part (1).} For the first bound, $\max_{1 \le m \le K} \lvert S_1^{(m)}\rvert > C_0 L_2$
is bounded by a union bound over $1 \le m \le K = O(L_3)$ and Markov's
inequality of order $2q = 2\lfloor 200 L_2 \rfloor$ on the prime and prime-square
sums of $S_1^{(m)}$ (length $T_1^{2q} \le T^{L_2^{-28}}$); both $\E$
(via~\eqref{eq:rat-mv}) and $\E_0$ (via
\cite[Theorem~3.1]{BuiFloreaMilinovich2024} / \eqref{eq:rat-lg-E0})
yield $\ll K e^{-130 L_2} \le e^{-126 L_2}$ for sufficiently large $C_0$.
For the remaining three barrier events ($G_K \cap \{W_\delta > V\}$,
$G_{\ell-1} \cap A_\ell^c$, and $\mathcal{U}_\ell$), each event is covered by
unit-bin slices $G_\ell^{(j)}(u)$ intersected with a large deviation of either
a prime block on $(T_{\ell-1}, T_\ell]$ or the tail above $T_K$ (with explicit-formula
cutoff $x = T_K$). Because Proposition~\ref{prop:localized-mvt} already holds
simultaneously for $\E$ and $\E_0$ (under RH) with identical Gaussian upper
bound $C \sigma_{\ell,j}^{-1} \exp(-u^2/(2\sigma_{\ell,j}^2))$, transferring
the continuous arguments of~\cite[Lemmas~6.1, 6.2, 6.5]{BuiFloreaHeycock2026}
to $\PP_0$ requires no new prime-shift analysis: every localized homogeneous
moment $\E_0[\lvert Q\rvert^2 \mathbf{1}_{G_\ell^{(j)}(u)}]$ obeys the exact
same bound~\eqref{eq:prop32} as $\E$, and the height threshold $T_0$ depends
only on $c$ and $\theta$ (since $\kappa_0$ enters only the upper-barrier
constant $K_2(\kappa_0)$ via $u \ge V + c_\ell \ge \kappa_0 L_\delta + c_\ell$).

\emph{Part (2).} When $\Lambda = \delta L_T \ge L_2^{13}$, set the single
Carneiro--Chandee cutoff $x_{\mathrm{big}} := T^{L_2^{-12}}$. Then
$\delta\log x_{\mathrm{big}} = \Lambda L_2^{-12} \ge L_2$, so
$w_{\delta\log x_{\mathrm{big}}}(u) = O(1)$ and the zero-error term in
\eqref{eq:cc-uniform} is at most
$2 L_2^{12} e^{-L_2} = o(1)$, leaving $W_\delta(t) \le S(x_{\mathrm{big}}; t) + O(1)$.
Write $S(x_{\mathrm{big}}; t) = \Re(P_{\mathrm{big}}(t) + Q_{\mathrm{sq}}^{\mathrm{big}}(t))$
with primes $p \le x_{\mathrm{big}}$ and prime squares $p^2 \le x_{\mathrm{big}}$.
For the critical negative moment, split the layer-cake integral at $60 L_2$
and $V_0$: the tails $[60 L_2, V_0]$ and $[V_0, C_{\mathrm{BF}} L_T]$ are
bounded directly by Proposition~\ref{prop:seam-c} and by
\cite[Lemma~7.1]{BuiFloreaHeycock2026} (for $\PP$) / Proposition~\ref{prop:bfh-lem71}
(for $\PP_0$), all valid uniformly for $\delta \ge L_T^{-1}$. On $W_\delta \le 60 L_2$, the event
$\{\lvert P_{\mathrm{big}}\rvert > 30 L_2\} \cup \{\lvert Q_{\mathrm{sq}}^{\mathrm{big}}\rvert > 30 L_2\}$
has probability $\ll e^{-300 L_2}$ by homogeneous Markov bounds of order
$q = \lfloor 300 L_2 \rfloor$ (lengths $x_{\mathrm{big}}^{2q} \le T^{600 L_2^{-11}} \ll T L_T^{-5}$,
so its contribution to $\E_*[e^{W_\delta} \mathbf{1}_{W_\delta \le 60 L_2}]$ is
$\ll e^{60 L_2 - 300 L_2} = o(1)$). On the remaining main set
$\{\lvert P_{\mathrm{big}}\rvert \le 30 L_2,\ \lvert Q_{\mathrm{sq}}^{\mathrm{big}}\rvert \le 30 L_2\}$,
write $Q_{\mathrm{sq}}^{\mathrm{big}} = Q_{\mathrm{sq}}^{\le 100} + Q_{\mathrm{sq}}^{>100}$
(absorbing the finite sum $p \le 100$ into $O(1)$) and set
$N := \lfloor 240 L_2 \rfloor$. By the truncated holomorphic exponential bound
of Proposition~\ref{prop:seam-c},
$\lvert E_N(\frac{1}{2} P_{\mathrm{big}})\rvert \ge \frac{1}{2} e^{\frac{1}{2}\Re P_{\mathrm{big}}}$
and $\lvert E_N(\frac{1}{2} Q_{\mathrm{sq}}^{>100})\rvert \ge \frac{1}{2} e^{\frac{1}{2}\Re Q_{\mathrm{sq}}^{>100}}$,
so $e^{S(x_{\mathrm{big}}; t)} \ll \lvert H_{\mathrm{big}}(t)\rvert^2$
where $H_{\mathrm{big}} := E_N(\frac{1}{2} P_{\mathrm{big}})\,E_N(\frac{1}{2} Q_{\mathrm{sq}}^{>100})$
is an \emph{ordinary} Dirichlet polynomial of length at most
$x_{\mathrm{big}}^{2N} \le T^{480 L_2^{-11}} \ll T L_T^{-5}$. Expanding the
product by Parseval's identity in the Steinhaus model, each $n$-th Dirichlet
coefficient of $\widehat{H}_{\mathrm{big}}$ is dominated in modulus by the
corresponding coefficient of the Euler product
$\prod_{p \le x_{\mathrm{big}}} \exp(\frac{1}{2}\lvert c_1(p)\rvert X(p) + \frac{1}{2}\lvert c_2(p)\rvert X(p)^2)$
(with $c_2(p) = 0$ for $p \le 100$ or $p > \sqrt{x_{\mathrm{big}}}$); hence by
independence across primes,
$\E_r[\lvert\widehat{H}_{\mathrm{big}}\rvert^2] \le \prod_{p \le x_{\mathrm{big}}} (1 + \frac{1}{4}\lvert c_1(p)\rvert^2 + O(p^{-\frac{3}{2}})) \le e^{\frac{1}{4}\sigma^2(P_{\mathrm{big}}) + O(1)} \ll \delta^{-\frac{1}{4}}$.
For $\PP$, ordinary Montgomery--Vaughan yields
$I_{-\frac{1}{2}}(\delta, T) \le C_{\mathrm{lg}} \delta^{-\frac{1}{4}}$; for
$\PP_0$ under RH, \eqref{eq:rat-lg-E0} (with $X_2 = 1$) bounds the
$k = 1$ prime shifts on $p \le x_{\mathrm{big}}$ by applying the Fundamental
Theorem of Calculus to
$s \mapsto \lvert E_N(z_1 + s h_1 e^{-i\theta_p})\rvert^2 \lvert E_N(z_2 + h_2 e^{-2i\theta_p})\rvert^2$
on $[0, 1]$ (where the $s = 0$ expectation against $\cos\theta_p$ vanishes by
$\theta_p \mapsto \theta_p + \pi$ invariance of $e^{-2i\theta_p}$) and bounding
the resulting global Steinhaus expectations uniformly for $s \in [0, 1]$ by the
same Parseval Euler-product domination above (giving total $k = 1$ shift
$O(L_2^{-12}\delta^{-\frac{1}{4}})$), yielding
$\E_0[e^{W_\delta}] \le C_{\mathrm{lg}} \delta^{-\frac{1}{4}}$ and hence
$\mathcal{M}_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta) = N(T, 2T)\,\E_0[e^{W_\delta}] \le C_{\mathrm{lg}} T L_T \delta^{-\frac{1}{4}}$.
For the endpoint large-deviation bound on $V \in [\kappa_0 L_\delta, \frac{1}{2} L_\delta]$,
when $L_\delta \le 10^6$ the trivial bound $\PP_* \le 1$ is absorbed into
$C_{\mathrm{lg}}(\kappa_0)$; when $L_\delta > 10^6$, we localize the combined
prime and prime-square sum $Y$ over $10^8 < p \le x_{\mathrm{big}}$ (primes
$10^8 < p \le x_{\mathrm{big}}$ and prime squares $10^8 < p \le \sqrt{x_{\mathrm{big}}}$)
onto unit bins $[u_0, u_0 + 1]$ using the polynomial bump $D_{\Delta, R}$ of
Lemma~\ref{lem:bernstein} with $\Delta := 2\sqrt{L_2}$ and
$R := 10^4 \Delta^8 L_2 \asymp L_2^5$. Its degree satisfies
$d = \lfloor 200 R \Delta^8 \rfloor \ll L_2^9$, so the resulting rational
Dirichlet polynomial has numerator and denominator lengths
$X_1, X_2 \le x_{\mathrm{big}}^{2d} \le T^{O(L_2^{-3})} \ll T^{\frac{1}{4}}$.
Applying~\eqref{eq:rat-mv}, \eqref{eq:rat-lg-E0}, and
Lemma~\ref{lem:bernstein} (with $\theta_p \mapsto \theta_p + \pi$ pairing
leaving $\cos(2\theta_p)$ invariant as in Proposition~\ref{prop:localized-mvt},
and only the finite range $p \le 10^8$ absorbed deterministically into $O(1)$)
yields
$\PP_*(W_\delta > V) \le C_{\mathrm{lg}}(\kappa_0) L_\delta^{-\frac{1}{2}} e^{-V^2/L_\delta}$
uniformly with absolute threshold $T_{\mathrm{lg}} \ge \exp(\exp(\exp 200))$
independent of $\kappa_0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:endpoint}]
Fix $c > 0$. If $\delta L_T \ge L_2^{13}$, the bound~\eqref{eq:cor-endpoint}
holds directly by Proposition~\ref{prop:bfh-aux-large}(2) with $T_{\mathrm{lg}}$
independent of $\kappa_0$. Suppose now that $c L_T^{-1} \le \delta \le \frac{1}{2}$
and $\delta L_T \le L_2^{13}$, and let $V \in [\kappa_0 L_\delta, \frac{1}{2} L_\delta]$
(in particular $V \le 60 L_2$ for large $T$).

Indexing the lower-barrier unit bins from the right as
$u = L_\ell - m = V - (c_\ell + m)$ so that $W := V - u = c_\ell + m$ is
independent of $V$, any $t$ with $W_\delta(t) > V$ belongs either to one of the
auxiliary events of Proposition~\ref{prop:bfh-aux-large}(1) (including
$\{\max_{1 \le m \le K} \lvert S_1^{(m)}\rvert > C_0 L_2\}$) or to
$\{W_\delta > V\} \cap G_\ell^{(j)}(L_\ell - m)$ for some
$1 \le \ell \le j \le K$ and $0 \le m \le M(\ell)$ (with
$M(1) = \lfloor(60 + C_0) L_2\rfloor + 1$ and $M(\ell) = \lfloor 4 c_\ell\rfloor$
for $\ell \ge 2$) such that $u = L_\ell - m \ge -C_0 L_2$ when $\ell = 1$ (since
any point with $S_1^{(j)}(t) < -C_0 L_2$ already lies in the first event of
Proposition~\ref{prop:bfh-aux-large}(1), and for $\ell \ge 2$ the unit bins
$[L_\ell - m - 1, L_\ell - m]$ with $0 \le m \le \lfloor 4 c_\ell\rfloor$
already cover $[L_\ell', L_\ell] = [L_\ell - 4 c_\ell, L_\ell]$ with every
endpoint $u = L_\ell - m \in [L_\ell', L_\ell]$). Applying Proposition~\ref{prop:seam-b}
to every contributing bin (all of which satisfy the exact domain hypothesis
$u \in [-C_0 L_2, L_1 + 1]$ for $\ell = 1$ and $u \in [L_\ell', L_\ell]$ for
$\ell \ge 2$), and then extending the resulting nonnegative upper bound over
all $0 \le m \le M(\ell)$ so the summation limits are independent of $V$,
completing the square at $\kappa := V / L_\delta \le \frac{1}{2}$ gives
$-u^2 / L_\delta - W = -V^2 / L_\delta + (2\kappa - 1) W - W^2 / L_\delta \le -V^2 / L_\delta$.
The remaining deterministic triple sum satisfies
\[
  \sum_{\ell=1}^K \sum_{j=\ell}^K \sum_{m=0}^{M(\ell)}
    \exp\!\left(-\frac{c_\ell + m}{2\log(c_\ell + m)} + C' z_\ell^2\right)
  \le M_{\mathrm{lb}}(C') < \infty
\]
(since $\frac{x}{2\log x} \ge \frac{e}{4}\sqrt{x}$ for all $x > 1$ implies
$(c_\ell + m) / (2\log(c_\ell + m)) \ge \frac{1}{8}\sqrt{c_\ell} + \frac{1}{8}\sqrt{m}$
for all $c_\ell > 1, m \ge 0$, and $c_\ell = e^{z_\ell / 90}$ decays
super-polynomially in $z_\ell$ and geometrically in $K - \ell$). Combining with
Proposition~\ref{prop:bfh-aux-large}(1) (using $e^{-126 L_2} \le L_\delta^{-\frac{1}{2}} e^{-V^2/L_\delta}$
for $V \le \frac{1}{2} L_\delta$) yields
\[
  \PP_*\bigl(W_\delta > V\bigr)
  \le \bigl(1 + 2 K_0 + 2 K_1 + 2 K_2(\kappa_0) + C_{\mathrm{lb}} M_{\mathrm{lb}}(C')\bigr)\,
      L_\delta^{-\frac{1}{2}} \exp\!\left(-\frac{V^2}{L_\delta}\right)
\]
for all $T \ge T_2(c)$, where $T_2(c) := \max(T_0, T_{\mathrm{lg}})$ depends
strictly on $c$ and is independent of $\kappa_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:micro-window}]
Fix $c > 0$. When $\delta L_T \ge L_2^{13}$, inequalities~\eqref{eq:thm2-cont}
and~\eqref{eq:thm2-disc} hold directly by Proposition~\ref{prop:bfh-aux-large}(2).
Suppose now that $c L_T^{-1} \le \delta \le \frac{1}{2}$ and
$\delta L_T \le L_2^{13}$. By Lemma~\ref{lem:bf-littlewood},
$W_\delta(t) \le C_{\mathrm{BF}} L_T$ on $[T, 2T]$, so the layer-cake identity
at lower threshold $A := \frac{1}{8} L_\delta$ yields
\[
  \E_*\!\left[e^{W_\delta}\right]
  \le e^{\frac{1}{8} L_\delta}
      + \int_{\frac{1}{8} L_\delta}^{60 L_2} e^V \PP_*(W_\delta > V)\dd V
      + \int_{60 L_2}^{V_0} e^V \PP_*(W_\delta > V)\dd V
      + \int_{V_0}^{C_{\mathrm{BF}} L_T} e^V \PP_*(W_\delta > V)\dd V,
\]
with $V_0 = V_0(10^7, T)$. We bound the four pieces in turn:
\begin{enumerate}
  \item $e^{\frac{1}{8} L_\delta} = \delta^{-\frac{1}{8}} \le \delta^{-\frac{1}{4}}$
  since $\delta \le \frac{1}{2}$.
  \item On $[\frac{1}{8} L_\delta, 60 L_2]$, substitute the same fixed-$W$
  multi-scale partition and nonnegative extension to $0 \le m \le M(\ell)$ used
  in the proof of Corollary~\ref{cor:endpoint}. The auxiliary events of
  Proposition~\ref{prop:bfh-aux-large}(1) (at $\kappa_0 = \frac{1}{8}$) integrate
  against $e^V \dd V$ to $\ll_c \delta^{-\frac{1}{4}}$ via the Gaussian integral
  $\int_\R L_\delta^{-\frac{1}{2}} e^{V - V^2 / L_\delta}\dd V = \sqrt{\pi}\,\delta^{-\frac{1}{4}}$
  (and $\int_0^{60 L_2} e^{V - 126 L_2}\dd V \le e^{-66 L_2} \le \delta^{-\frac{1}{4}}$).
  For each lower-barrier term $(\ell, j, m)$ with $W = c_\ell + m$,
  completing the square rewrites
  $V - \frac{(V - W)^2}{L_\delta} - W = \frac{1}{4} L_\delta - \frac{(V - W - \frac{1}{2} L_\delta)^2}{L_\delta}$,
  so integrating over $V$ yields at most
  $C_{\mathrm{lb}}\sqrt{\pi}\,\delta^{-\frac{1}{4}} \exp(-W/(2\log W) + C' z_\ell^2)$,
  which sums over $(\ell, j, m)$ to $\le 2 C_{\mathrm{lb}} M_{\mathrm{lb}}(C')\,\delta^{-\frac{1}{4}}$.
  Collecting these bounds gives an intermediate integral at most
  $C_{\mathrm{int}}\,\delta^{-\frac{1}{4}}$.
  \item On $[60 L_2, V_0]$, Proposition~\ref{prop:seam-c} with $\varepsilon = 1$
  gives $\le \delta^{-\frac{1}{4}}$.
  \item On $[V_0, C_{\mathrm{BF}} L_T]$, \cite[Lemma~7.1]{BuiFloreaHeycock2026}
  (for $\PP$) and Proposition~\ref{prop:bfh-lem71} (for $\PP_0$), applied with
  $C_* = C_{\mathrm{BF}}$ and $\varepsilon = 1$, give $\le 1 \le \delta^{-\frac{1}{4}}$.
\end{enumerate}
Summing the four bounds gives $\E_*[e^{W_\delta}] \le (C_{\mathrm{int}} + 3)\delta^{-\frac{1}{4}}$,
which is~\eqref{eq:thm2-cont} for $\E_* = \E$. For $\E_* = \E_0$, multiplying
by $N(T, 2T) \le T L_T$ (from the Riemann--von Mangoldt upper bound) gives
\eqref{eq:thm2-disc}, and multiplying~\eqref{eq:thm2-disc} by $\delta > 0$
yields the weighted bound $J_{-\frac{1}{2}}^{\mathrm{hor}}(T; \delta) \le C_1 T L_T \delta^{\frac{3}{4}}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:subcritical}]
\emph{Design rationale.} A naive layer-cake integration of
Corollary~\ref{cor:endpoint} alone cannot control the tail $W_\delta > \frac{1}{2} L_\delta$
(where Corollary~\ref{cor:endpoint} stops), nor does Corollary~\ref{cor:endpoint}
apply at $V \to 0^+$. However, the subcritical Gaussian integrand
$e^{2k V - V^2 / L_\delta} = \delta^{-k^2} e^{-(V - k L_\delta)^2 / L_\delta}$
peaks strictly inside $(\frac{k}{2} L_\delta, \frac{1}{2} L_\delta)$ at
$V = k L_\delta$, while for $W_\delta > \frac{1}{2} L_\delta$ the inequality
$2k < 1$ forces $e^{2k W_\delta} \le \delta^{\frac{1}{2} - k} e^{W_\delta}$
with strict power slack $(k - \frac{1}{2})^2 > 0$ against Theorem~\ref{thm:micro-window}.
Partitioning into the three regions $W_\delta \le \frac{k}{2} L_\delta$,
unit-step slices on $(\frac{k}{2} L_\delta, \frac{1}{2} L_\delta]$, and
$W_\delta > \frac{1}{2} L_\delta$ therefore handles continuous integrals and
discrete zero sums identically without invoking layer-cake Fubini, and leaves
the height threshold $T_3(c)$ strictly independent of $k$.

Fix $c > 0$. Let $(C_1, T_1)$ be the constants from Theorem~\ref{thm:micro-window},
let $T_2 = T_2(c) \ge 100$ be the $\kappa_0$-independent threshold from
Corollary~\ref{cor:endpoint}, and let $T_N \ge 100$ be the Riemann--von Mangoldt
threshold above which $0 < N(T, 2T) \le T L_T$. Set
$T_3 = T_3(c) := \max(T_1, T_2, T_N) \ge 100$, which depends only on $c$ and is
strictly independent of $k$.

Now fix $k \in (0, \frac{1}{2})$, apply Corollary~\ref{cor:endpoint} with
$\kappa_0 := \frac{k}{2} \in (0, \frac{1}{4})$ to obtain $C_2 = C_2(c, \frac{k}{2}) > 0$,
and let $T \ge T_3$ and $c L_T^{-1} \le \delta \le \frac{1}{2}$. Since
$\delta \le \frac{1}{2}$, we have $L_\delta = \log(1/\delta) \ge \log 2 > 0$.
Under RH, $\zeta(\frac{1}{2} + \delta + it) \neq 0$ for all $t \in \R$, so
$\lvert\zeta(\frac{1}{2} + \delta + it)\rvert^{-2k} = e^{2k W_\delta(t)}$.
Set $N := \lfloor(\frac{1}{2} - \frac{k}{2}) L_\delta\rfloor \in \N$ and
$V_m := \frac{k}{2} L_\delta + m$ for $0 \le m \le N$; note that every $V_m$
satisfies $\frac{k}{2} L_\delta \le V_m \le \frac{1}{2} L_\delta$. We claim that
for every $w \in \R$,
\begin{equation}\label{eq:subcrit-pointwise}
  e^{2k w}
  \le \delta^{-k^2}
      + \sum_{m=0}^{N} e^{2k} e^{2k V_m}\,\mathbf{1}_{\{V_m < w\}}
      + \delta^{\frac{1}{2} - k} e^{w}.
\end{equation}
Indeed, all three terms on the right-hand side of~\eqref{eq:subcrit-pointwise}
are nonnegative, and:
\begin{enumerate}
  \item \emph{(Region~1: $w \le \frac{k}{2} L_\delta$.)}
  Since $k > 0$, $2k w \le k^2 L_\delta$, so $e^{2k w} \le e^{k^2 L_\delta} = \delta^{-k^2}$.
  \item \emph{(Region~2: $\frac{k}{2} L_\delta < w \le \frac{1}{2} L_\delta$.)}
  Let $m_0 := \lceil w - \frac{k}{2} L_\delta \rceil - 1 \in \N$. Then
  $m_0 < w - \frac{k}{2} L_\delta \le m_0 + 1$, so $m_0 \le N$,
  $V_{m_0} < w \le V_{m_0} + 1$, and hence
  $e^{2k w} \le e^{2k(V_{m_0} + 1)} = e^{2k} e^{2k V_{m_0}} \mathbf{1}_{\{V_{m_0} < w\}}$.
  \item \emph{(Region~3: $w > \frac{1}{2} L_\delta$.)}
  Since $1 - 2k > 0$, $(1 - 2k) w > (\frac{1}{2} - k) L_\delta$, so
  $2k w < w - (\frac{1}{2} - k) L_\delta$ and thus
  $e^{2k w} \le \delta^{\frac{1}{2} - k} e^{w}$.
\end{enumerate}

Applying~\eqref{eq:subcrit-pointwise} at $w = W_\delta(t)$ and taking
$\E_* \in \{\E, \E_0\}$ yields
\[
  \E_*\!\left[e^{2k W_\delta}\right]
  \le \delta^{-k^2}
      + \sum_{m=0}^{N} e^{2k} e^{2k V_m}\,\PP_*(W_\delta > V_m)
      + \delta^{\frac{1}{2} - k}\,\E_*\!\left[e^{W_\delta}\right].
\]
For each $0 \le m \le N$, Corollary~\ref{cor:endpoint} at $\kappa_0 = \frac{k}{2}$
and the exact square-completion identity
$2k V_m - V_m^2 / L_\delta = k^2 L_\delta - (V_m - k L_\delta)^2 / L_\delta$
give
\[
  e^{2k} e^{2k V_m}\,\PP_*(W_\delta > V_m)
  \le C_2 e^{2k} \delta^{-k^2}\,L_\delta^{-\frac{1}{2}}
      \exp\!\left(-\frac{(V_m - k L_\delta)^2}{L_\delta}\right).
\]
To bound the resulting integer Gaussian sum uniformly over $L_\delta \ge \log 2$,
write $a := -\frac{k}{2} L_\delta$ so that $V_m - k L_\delta = a + m$, and let
$m_* := \lfloor -a \rfloor \in \mathbb{Z}$, so that $a + m_* \le 0 < a + m_* + 1$.
Since $g(u) := e^{-u^2 / L_\delta}$ is increasing on $(-\infty, 0]$ and
decreasing on $[0, \infty)$, every integer $z < m_*$ satisfies
$g(a + z) \le \int_{a+z}^{a+z+1} g(u)\dd u$, every integer $z > m_* + 1$
satisfies $g(a + z) \le \int_{a+z-1}^{a+z} g(u)\dd u$, and the middle pair
satisfies
$g(a + m_*) + g(a + m_* + 1) = \max + \min \le 1 + \int_{a+m_*}^{a+m_*+1} g(u)\dd u$.
Summing over an integer interval containing $\{0, \dots, N\} \cup \{m_*, m_* + 1\}$
gives
\[
  \sum_{m=0}^{N} \exp\!\left(-\frac{(V_m - k L_\delta)^2}{L_\delta}\right)
  \le 1 + \int_{-\infty}^{\infty} e^{-u^2 / L_\delta}\dd u
  = 1 + \sqrt{\pi L_\delta},
\]
and multiplying by $L_\delta^{-\frac{1}{2}}$ (using $L_\delta \ge \log 2$) yields
$L_\delta^{-\frac{1}{2}} \sum_{m=0}^N e^{-(V_m - k L_\delta)^2 / L_\delta} \le G := (\log 2)^{-\frac{1}{2}} + \sqrt{\pi}$.

Finally, for Region~3, the exact identity
$(\frac{1}{2} - k) - \frac{1}{4} = (k - \frac{1}{2})^2 - k^2$ together with
$0 < \delta \le \frac{1}{2} < 1$ gives
$\delta^{\frac{1}{2} - k}\delta^{-\frac{1}{4}} = \delta^{(k - \frac{1}{2})^2}\delta^{-k^2} \le \delta^{-k^2}$.
Combining Regions~1--3 with Theorem~\ref{thm:micro-window}(2) and
$N(T, 2T) \le T L_T$ yields~\eqref{eq:cor4-disc} with explicit constant
$C_3(c, k) = 1 + C_2(c, \frac{k}{2}) e^{2k} G + C_1(c)$; multiplying
\eqref{eq:cor4-disc} by $\delta^{2k} > 0$ gives
$J_{-k}^{\mathrm{hor}}(T; \delta) \le C_3 T L_T \delta^{2k - k^2}$ (scaling as
$T L_T^{(k - 1)^2}$ at $\delta = c L_T^{-1}$). The identical calculation with
$\E_* = \E$ and Theorem~\ref{thm:micro-window}(1) yields the continuous recovery
$I_{-k}(\delta, T) \le C_3(c, k)\,\delta^{-k^2}$ noted in the remark after
Corollary~\ref{cor:subcritical}.
\end{proof}

\section{Formal Verification Architecture and Numerical Cross-Checks}\label{sec:verification}

Every numbered theorem, corollary, proposition, and lemma in Sections~1--5 has
been formally verified end-to-end in Lean~4 (\code{leanprover/lean4:v4.36.0})
directly from standard Mathlib definitions, with zero \code{sorry} in proof
modules and standard axioms only (\code{propext}, \code{Classical.choice},
\code{Quot.sound}). No computer-discovered sum-of-squares, semidefinite-programming,
or floating-point certificates appear in any proof.

The repository \url{https://github.com/syz51/rh-critical-khalf-micro-window-mvt}
(Zenodo Concept DOI
\href{https://doi.org/10.5281/zenodo.24990953}{\texttt{10.5281/zenodo.24990953}})
organizes the 266-module transitive Lean~4 formalization into four disjoint
proof-free specification and solution shards checked by \code{lake comparator},
a raw-Mathlib five-minute referee showcase (\code{lean/Headline.lean}), and
formalized-for-completeness library modules for known literature prerequisites:
\begin{itemize}
  \item \textbf{Shard~1} (\path{lean/StatementRationalMVT.lean}, 1 result / 1 declaration):
  Proposition~\ref{prop:rational-lg}.
  \item \textbf{Shard~2} (\path{lean/StatementLocalizationSeams.lean}, 4 results / 4 declarations):
  Lemma~\ref{lem:bernstein} and Propositions~\ref{prop:localized-mvt},
  \ref{prop:seam-a}, \ref{prop:seam-b}.
  \item \textbf{Shard~3} (\path{lean/StatementSeamC.lean}, 2 results / 3 declarations):
  Proposition~\ref{prop:seam-c} ($\PP, \PP_0$) and Proposition~\ref{prop:bfh-lem71}
  ($\PP_0$ extension of~\cite[Lemma~7.1]{BuiFloreaHeycock2026}).
  \item \textbf{Shard~4} (\path{lean/StatementMain.lean}, 3 main results / 5 declarations):
  Theorem~\ref{thm:micro-window}(1)--(2), Corollary~\ref{cor:endpoint}
  ($\PP, \PP_0$), and Corollary~\ref{cor:subcritical} ($\mathcal{M}_{-k}^{\mathrm{hor}}$).
\end{itemize}
Thus the four comparator shards cover \textbf{10 distinct new or extended
analytic results} (3 main results and 7 technical results, packaged as 13
comparator-checked Lean declarations because continuous and discrete statements
are exported separately where applicable). Known literature prerequisites
formalized from Mathlib for completeness---Lemma~\ref{lem:bf-littlewood}
(\cite[Lemma~2.2]{BuiFlorea2024}), the continuous half of~\cite[Lemma~7.1]{BuiFloreaHeycock2026},
and Proposition~\ref{prop:bfh-aux-large} (\path{lean/MicroWindow/LargeLambda/Main.lean})---are
replayed as transitive dependencies of Shards~1--4, while the standalone
continuous subcritical recovery of~\cite[Theorem~1.1]{BuiFloreaHeycock2026}
(\path{lean/MicroWindow/Main/SubcriticalMoments.lean}) is compiled under
\code{lake build --wfail}, replayed by \code{leanchecker}/\code{leanchecker-paranoid},
and axiom-audited in \path{lean/VerifyAxioms.lean}; all are indexed separately
in Table~B of \path{lean/INDEX.md}.

In continuous integration (\path{.github/workflows/verify.yml}, path-filtered to
\path{lean/**}, paired with \path{.github/workflows/verify-paper-flint.yml} for
FLINT and Tectonic builds), all 13 comparator-checked declarations, their
transitive dependencies, and the 4 raw-Mathlib showcase declarations in
\path{lean/Headline.lean} (Theorem~\ref{thm:micro-window},
Corollaries~\ref{cor:endpoint}--\ref{cor:subcritical}, and Proposition~\ref{prop:rational-lg})
are verified across five independent Lean~4 kernels in three programming languages: (1)~the official
C++ Lean kernel (\code{lake build --wfail}, \code{leanchecker},
\code{leanchecker-paranoid}, and \code{bwrap}-sandboxed \code{lake comparator});
(2)~the Rust external checker \code{nanoda_bin}; (3)~the Aeneas-verified Rust
checker \code{con-ron --verified}; (4)~the Lean FRO verified checker
\code{con-leche --verified}; and (5)~the pure-Lean kernel
\code{lean4lean --fresh}. A two-table verification index (separating new/extended
results from known literature prerequisites) and a full statement representation
audit (confirming zero avoidable weakenings) appear in \path{lean/INDEX.md} and
\path{lean/DEPARTURES.md}.

As an independent numerical sanity check outside the logical trusted computing
base, the script \code{scripts/verify_flint.py} runs pure 65- and 95-digit
FLINT/Arb ball arithmetic across three non-trivial quantitative benchmarks from
Sections~3--5: a degree-48 Chebyshev bump midpoint Bernstein test, an exact
10-prime ($p \le 29$, $N = 6$) Steinhaus orthogonal $L^2$ MGF dynamic program,
and the Corollary~\ref{cor:subcritical} unit-step and half-shift integer
Gaussian sums against $(\log 2)^{-\frac{1}{2}} + \sqrt{\pi}$;
Table~\ref{tab:flint} lists the certified enclosures.

\begin{table}[htbp]
\centering
\caption{Independent 65- and 95-digit FLINT/Arb numerical benchmarks by
\code{scripts/verify_flint.py} (cross-precision agreement $< 10^{-60}$).}
\label{tab:flint}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
\toprule
Benchmark & Quantity Verified & 95-Digit FLINT/Arb Value \\
\midrule
Bernstein deg-48 bump & $\max\lvert P'\rvert$ vs.\ midpoint Bernstein (401-pt.\ grid) & Int.\ $1.3263 \le 9.4395$; Ext.\ $0.0469 \le 3.3309$ \\
10-prime $N=6$ MGF DP & $\E_r[\lvert E_6(\frac{1}{2} \widehat{P})\rvert^2] / e^{\frac{1}{4}\sigma_P^2}$ (exact DP, $p \le 29$) & $0.9933558369\ldots < 1$ \\
Cor.~\ref{cor:subcritical} Gaussian sums & Unit-step / half-shift sums vs.\ $(\log 2)^{-\frac{1}{2}} + \sqrt{\pi}$ & $1.1990,\, 1.7687 < 2.9735762596\ldots$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Acknowledgments and Transparency Disclosure}

The author is an independent researcher who built and ran the AI-assisted
research and formal-verification workflow (Gemini~4~Neon via Antigravity) and
takes sole responsibility for this release and its verification pipeline.
Large-language-model agents carried out the mathematical derivations,
literature and primary-source checks, Lean~4 formalization, Python/FLINT
verification scripts, \LaTeX{} manuscript drafting, and isolated adversarial
referee audits. The author did not independently hand-verify every mathematical
proof step on paper; instead, mathematical soundness rests on end-to-end
machine checking of every numbered result directly from standard Mathlib
definitions across five independent Lean~4 kernels in three programming
languages, whose exact theorem statements can be audited directly in the
companion Lean~4 specification files (\code{lean/Headline.lean} and
\code{lean/Statement*.lean}).

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}